\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.95in,centering,headheight=15pt,headsep=19pt,footskip=28pt]{geometry}
\usepackage{xcolor}
\usepackage{fancyhdr}
\ifdefined\XeTeXversion
  \usepackage[no-math]{fontspec}
  \IfFontExistsTF{Times New Roman}{\setmainfont{Times New Roman}}{\setmainfont{TeX Gyre Termes}}
\fi
\definecolor{ink}{RGB}{25,53,81}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu, Chuyu Liu},
pdftitle={Shuffle Ideals of Nilpotent-Invariant Grassmannians: Rectangular Primality and Integral Bases}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Shuffle Ideals of Nilpotent-Invariant\\[3pt] Grassmannians\par}
\vspace{6pt}
{\Large Rectangular Primality and Integral Bases\par}
\vspace{13pt}
{\large Chunqing Liu \qquad Chuyu Liu\par}
\end{center}
\begin{abstract}
We prove that the shuffle linear forms and the Pl\"ucker quadrics generate a geometrically prime ideal for every rectangular nilpotent Jordan type and every plane dimension. This proves Conjecture~12 of Hahn, Nebe, Stanojkovski and Sturmfels over arbitrary fields. For block lengths differing by at most one we obtain geometric radicality, a criterion for primality and degreewise freeness over the integers. The argument starts with a monic polynomial in place of a common Jordan block. A filtration by row and column counts gives an integral Pl\"ucker monomial basis, compatible with arbitrary specialization. A distinguished coordinate acts injectively. We then realize the original homogeneous quotient as the coordinate ring of a union of Schubert cones, using a common standard monomial basis in every degree. We also construct integral bases for several families of degree-one quotients with unequal block lengths.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 14M15. Secondary 13P10, 17B67, 05E05.\par}
\smallskip
\noindent{\small\textit{Keywords.} Shuffle equations, invariant subspaces, Pl\"ucker ideals, affine Schubert varieties, integral bases.\par}

\section{Introduction}

Let $T$ be a nilpotent endomorphism of a $D$-dimensional vector space $V$ over a field $k$. A stable $m$-plane has a Pl\"ucker vector $\xi$ satisfying
\[
                  \bigwedge\nolimits^m(1+zT)\,\xi=\xi .
\]
This is a polynomial identity in $z$. Its coefficients give linear forms on $E=\bigwedge^m V$. Together with the Pl\"ucker quadrics these forms cut out the stable planes on geometric points. The question addressed here is whether they already generate the homogeneous ideal of the cone.

Write $S=\operatorname{Sym}(E^*)$, with irrelevant ideal $\mathfrak m=S_{>0}$, and let $I_{\rm Pl}$ be the full ordinary Grassmannian ideal. Our ideal and quotient are
\begin{equation}\label{eq:ideal}
\begin{split}
 L_j&=[z^j]\bigwedge\nolimits^m(1+zT),\\
 J(T,m)&= I_{\rm Pl}+(\lambda L_j:\lambda\in E^*,\ 1\le j\le m),\\
 A(T,m)&= S/J(T,m).
\end{split}
\end{equation}
For a partition $\ell=(\ell_1,\ldots,\ell_d)$ of $D$, take the integral Jordan matrix with those block lengths. We use a subscript on a ring or an ideal when specifying the base. For the ordinary Grassmannian we use the integral straightening relations in all exchange sizes, as in \cite[(5.15), Proposition~5.16]{MWY}. Ordinary straightening expresses products in the standard tableaux over $\mathbb Z$. For $m=0$ we use the independent coordinate $p_{\varnothing}$. For $m>0$, on the generic matrix, the diagonal leading terms of the standard products have unit coefficients and are distinct, since the ordered rows of a tableau recover its columns. This proves independence over every base and the asserted presentation of the ordinary cone.

For a nonnegative integer $s\le D$, fill the blocks in decreasing order of capacity until $s$ places have been used. Let $G_\ell(s)$ denote the resulting multiset of $d$ occupancies, including zeros.
\begin{theorem}\label{thm:main}
Let $0\le m\le D$. Suppose the largest and smallest parts of $\ell$ differ by at most one.
\begin{enumerate}
\item Over every field $k$, $J_k(T,m)$ is geometrically radical and $J_k(T,m):\mathfrak m^\infty=J_k(T,m)$.
\item It is geometrically prime if and only if the entries of $G_\ell(m)$ can be paired bijectively with those of $G_\ell(D-m)$ so that their sums, with multiplicity, are the parts of $\ell$. In particular it is geometrically prime for every rectangle $(L^d)$.
\item Every homogeneous component of $A_{\mathbb Z}(T,m)$ is a finite free abelian group. For $d\ge2$ and $0<m<D$, its rank in each positive degree is the standard monomial count \eqref{eq:affine-count}. Corollary~\ref{cor:integral-paths} realizes the basis by products of integral linear forms.
\end{enumerate}
\end{theorem}

For the rectangle this answers \cite[Conjecture~12]{HNSS} in its stated range $d,L\ge2$, $1\le m<dL$. The parameters $(n,\ell,r)$ there are $(D,m,L)$ here. The right action on rows in that paper becomes our downward shift after identifying rows with column vectors and reversing each chain. This induces only a signed permutation of Pl\"ucker coordinates.

\begin{example}
Let $D=4$, $m=2$, $Te_3=e_1$, $Te_4=e_2$ and $Te_1=Te_2=0$.
The linear equations are $p_{34}=0$ and $p_{14}=p_{23}$. The single ordinary Pl\"ucker relation then gives
\[
         A(T,2)=k[p_{12},p_{13},p_{14},p_{24}]/(p_{14}^2-p_{13}p_{24}).
\]
The degree-$r$ dimension is $(r+1)^2$, and multiplication by $p_{12}$ is injective, including in characteristic two. The count is the case $d=m=2$ of Theorem~\ref{thm:prefix}. The injectivity is an instance of Corollary~\ref{cor:vacuum}.
\end{example}

\subsection{The homogeneous question}

Kreiman, Lakshmibai, Magyar and Weyman studied equations for affine Schubert varieties and the basic representation \cite{KLMW,KLMWI}. Muthiah, Weekes and Yacobi proved the type $A$ affine Grassmannian equation theorem \cite[Theorem~3.26]{MWY}, using the linear description of \cite{KLMWI} recalled in \cite[Theorem~3.37]{MWY}. Their finite-dimensional questions distinguish reducedness of a projective scheme from saturation of its defining ideal \cite[Conjectures~7.8 and 7.11]{MWY}. We use the version numbers specified in the bibliography for preprint locators. In particular we refer to the explicit prime-ideal statement of \cite[p.~10]{HNSS}, where the published numbering of \cite{MWY} is used.

The projective assertion for rectangles has a precise antecedent. Pappas and Rapoport introduced the schemes $X(r,e,d)$ with the stability and characteristic polynomial conditions for every $0\le r\le ed$ \cite[\S6, Proposition~6.5]{PR}. Put $(r,e)=(m,L)$. By \cite[Theorems~2.3, 2.4 and 3.6]{MWYLocal}, the shuffle scheme is this scheme, and the matrix model controlling it is reduced. For clarity, Theorem~3.6 there is stated for $1\le L\le m$. When $L>m>0$, Cayley--Hamilton with characteristic polynomial $X^m$ gives $N_{m,L}=N_{m,m}$ as matrix schemes, since $A^m=0$ implies $A^L=0$ over every test ring. The case $m=0$ is immediate. For positive $m$, the frame bundle maps smoothly to the reduced matrix scheme, and reducedness descends through the frame torsor. Irreducibility over the algebraic closure is \cite[Theorem~11]{HNSS}. This gives primality of the saturated ideal. It leaves open the vanishing of
\[
 H^0_{\mathfrak m}(S/J)=(J:\mathfrak m^\infty)/J .
\]
Even a computation on every projective chart cannot detect this module. In the other direction, arbitrary Jordan types need not give reduced schemes. For $(4,2,2)$ and $m=4$, \cite[pp.~7--9]{HNSS} exhibits a Pl\"ucker coordinate outside the ideal whose square lies in it.

\subsection{Method and further results}

First take $d$ identical blocks of size $m$ and allow their common characteristic polynomial $f$ to vary. Theorem~\ref{thm:prefix} constructs a basis of the degree-$r$ equation quotient of size $\binom{d+r-1}{r}^{m}$. The count is familiar from affine Demazure modules \cite[Theorems~1--2]{FL}. Factorization and collisions in families have a counterpart in global Demazure modules and Beilinson--Drinfeld Schubert varieties \cite[Theorems A and B]{DFF}. Our starting point is a presentation in ordinary Pl\"ucker coordinates over the coefficient ring of $f$. The proof filters a tensor of exterior powers by the numbers of vectors in each row and color. A bound on a ratio of characteristic polynomials turns each successive piece into a problem of monic factorization. The same coordinates give a monic Gr\"obner basis after straightening (Theorem~\ref{thm:groebner}).

One Pl\"ucker coordinate carries each basis element to a distinct basis element in the next degree. Its localization is a Laurent polynomial ring over the base with further polynomial variables. This proves injectivity into the chart in all degrees, including at multiple roots. For a general window we impose two coordinate subspaces inside a larger cone. The two individual quotients have just been identified with actual cone rings. In a common fundamental-weight embedding, the standard monomials of Chiriv\`i, Fang and Littelmann \cite{CFL} compute the sum of their ideals as an intersection of prime ideals, degree by degree. This second step controls the vertex even when the resulting cone has several components.

For more general lengths the degree-one problem already has two competing divisibility conditions. Appendices~\ref{app:roots} and~\ref{app:three} give a simultaneous straightening rule, a flat family with prescribed common roots and a basis when both divisibility widths are at most three. The unrestricted degree-one torsion problem remains open here. No assertion on an infinite homogeneous coordinate ring is needed.

\section{Monic factors and the linear equations}\label{sec:factors}

All rings are commutative with identity. A monic polynomial of specified degree $a$ is given by $a$ coefficient slots below its leading term, and the monic polynomial of degree zero is $1$. A basis after arbitrary base change means the isomorphism from the free module with the indicated index set, including for the zero ring. Write
\[
       P_g(t)=(-t)^a g(-1/t)=\prod_{j=1}^a(1+tx_j)
       \qquad\left(g(X)=\prod_{j=1}^a(X-x_j)\right).
\]
The $x_j$ are formal letters for symmetric functions. Thus $P_g$ has constant term $1$ and degree at most $a$. Its coefficients recover $g$ when $a$ is specified.

\begin{lemma}\label{lem:frame}
On a Grassmannian chart over any base, for a frame of an $m$-plane $U$ with wedge $\xi$, the equations
\[
                 \bigwedge\nolimits^m(1+tT)\xi=P_f(t)\xi
\]
for a monic $f$ of degree $m$ impose exactly $TU\subseteq U$ and $\det(X-T|_U)=f(X)$ as scheme conditions.
\end{lemma}
\begin{proof}
Complete the frame locally to a basis. In degree one in $t$, the coordinates with exactly one outside vector give all entries of $U\to V/U$ induced by $T$, up to unit signs. Modulo them the left side is $\det(1+tT|_U)\xi$. The coefficient of the frame wedge gives the remaining equations, since the determinant equals $P_{\det(X-T|_U)}(t)$.
\end{proof}

For nilpotent $T$ and $f=X^m$, stability suffices over fields. Over the dual numbers, if $Te_1=e_0$ and $Te_0=0$, the stable line generated by $e_0+\epsilon e_1$ has restriction $\epsilon$. Its characteristic polynomial is $X-\epsilon$.

\subsection{The exterior basis}

Let $f\in B[X]$ be monic of degree $N$, and let $\mathcal F_a(f)$ be the coefficient ring of $f=gh$, with $g,h$ monic of degrees $a,N-a$. The following version of the factorization calculation specifies the coordinates and signs that will be used later.

\begin{lemma}\label{lem:factor}
For $0\le a\le N$, the Schur classes $s_\nu(x)$ for partitions $\nu\subseteq (N-a)^a$ form a $B$-basis of $\mathcal F_a(f)$. There is a $B$-linear isomorphism to $\bigwedge^a(B[X]/(f))$ given by
\begin{equation}\label{eq:wedge-map}
       s_\nu(x)\ \longmapsto\
       X^{\nu_a}\wedge X^{\nu_{a-1}+1}\wedge\cdots
                       \wedge X^{\nu_1+a-1}.
\end{equation}
If $S$ denotes multiplication by $X$, multiplication by $\prod_j b(x_j)$ corresponds to $\bigwedge^a b(S)$ for every $b\in B[X]$. In particular $P_g(t)$ acts as $\bigwedge^a(1+tS)$.
\end{lemma}

\begin{proof}
The case $a=0$ is immediate. Eliminate $h$ by expanding $P_f/P_g$ at $t=0$. All coefficients of index $j>N-a$ must vanish, and these relations suffice by multiplying back by $P_g$. Filter by total degree in the $x_j$, placing $B$ in degree zero. The top part of the relation of index $j$ is $(-1)^j h_j(x)$, where $h_j$ is the complete symmetric function. If $\nu_1>N-a$, every entry in the first row of the Jacobi--Trudi determinant is such an $h_j$. Expansion along that row expresses $s_\nu$ in smaller filtration degree. The Schur basis of symmetric polynomials thus gives spanning.

Multiply a symmetric polynomial by $\Delta_x=\det(x_i^{j-1})_{i,j=1}^a$ and reduce in
\[
                   B[x_1,\ldots,x_a]/(f(x_1),\ldots,f(x_a)).
\]
This operation kills the relations and all their multiples. Indeed, divide $f(Y)$ by $g(Y)$ in this ring with remainder $u(Y)$ of degree less than $a$. Since $u(x_i)=0$ for each $i$, the adjugate of the Vandermonde matrix shows that $\Delta_x$ kills every coefficient of $u$. For the monic quotient $v$ it follows that $\Delta_x P_f/P_g=\Delta_x P_v$.

The images of the displayed Schur classes are the determinants of all increasing exponent sets in $[0,N-1]$. Their monomial supports are disjoint and each has a unit coefficient. They are independent even in characteristic two. Identifying these determinants with exterior basis vectors proves \eqref{eq:wedge-map}. Multiplying row $i$ by $b(x_i)$ and reducing each column modulo $f$ proves the operator assertion.
\end{proof}

\subsection{The whole group of principal units}

Use a Jordan basis $e_{i,j}$ with $0\le j<\ell_i$ and $Te_{i,j}=e_{i,j-1}$, interpreting a negative index as zero. For $0\le a_i\le\ell_i$ and $\sum_i a_i=m$, let $M_a$ be the corresponding summand of $\bigwedge^m V_{\mathbb Z}$, the ordered tensor product of $\bigwedge^{a_i}$ of the individual chains. Put $b_i=\ell_i-a_i$. Define
\begin{equation}\label{eq:block}
 R_{\ell,a}=\mathbb Z[\{P_i,Q_i\}_i]/
        \bigl(P_iQ_i=X^{\ell_i}\ (\text{all }i),\
                         \textstyle\prod_i P_i=X^m\bigr),
\end{equation}
where $P_i,Q_i$ are monic in $X$ of degrees $a_i,b_i$. The brackets stand for nonleading coefficients and identities are imposed coefficientwise. Here $P_i$ denotes a monic factor, whereas $P_{P_i}(t)$ denotes its reversed polynomial with signs.

\begin{lemma}\label{lem:units}
Let $N=\max\ell_i$. The summand of $A_{\mathbb Z}(T,m)_1$ of occupancy $a$ is canonically $R_{\ell,a}$ as a module in the indicated bases. For any ring $B$, putting $M_{a,B}=M_a\otimes B$, one has
\[
 M_{a,B}^{\,1+XB[X]/(X^N)}
    =\bigcap_{j>0}\ker(L_j|_{M_{a,B}})
    \simeq \operatorname{Hom}_B(R_{\ell,a}\otimes B,B).
\]
The superscript denotes invariance under the group scheme of principal units acting by the same polynomial in $T$ on every chain.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:factor} to the dual of each chain. On their tensor product the transpose of the action of $b(T)$ is multiplication by $\prod_x b(x)$, with $x$ running over the formal roots of all $P_i$. For $b(X)=1+\sum_{j=1}^{N-1}z_jX^j$, every nonconstant parameter coefficient is a positive-degree symmetric polynomial in all these letters. It lies in the ideal of their elementary symmetric functions of positive degree. Conversely $b(X)=1+tX$ gives all those elementary symmetric functions. For $N=1$ they already vanish. The sum of the transpose images is therefore exactly this ideal, which imposes $\prod_i P_i=X^m$. There are no ordinary Pl\"ucker relations in degree one. This proves equality of integral row modules. Taking the presented quotient commutes with every base change. Its $B$-dual gives precisely the stated simultaneous kernel.
\end{proof}

The proof does not tensor a kernel through a nonflat extension. In fact compatibility of this fixed module over $\mathbb Z$ with every extension of scalars is equivalent to torsion-freeness of $R_{\ell,a}$, by Smith normal form. Nor may one take only rational points of the group. Over $\mathbb F_2$, in three chains of length two with one vector per chain, abbreviate a tensor by its three indices. The change in
\[
                    e_{110}+e_{101}+e_{011}+e_{100}
\]
under $(1+tT)^{\otimes 3}$ is $(t+t^2)e_{000}$. It vanishes for each $t\in\mathbb F_2$ and is nonzero as a polynomial.

\begin{remark}
The equal-length case of \eqref{eq:block} has a classical description. For a nonempty subset $I$ of chains, put $a_I=\sum_{i\in I}a_i$ and $\ell_I=\sum_{i\in I}\ell_i$. The complete symmetric functions of the letters in $I$ vanish in degrees greater than
$\min(m,\ell_I)-a_I$. Indeed, the inverse of $\prod_{i\in I}P_{P_i}(t)$ is both the product of the reversed complementary factors in $I$ and the product of the reversed particle factors outside $I$. Conversely the singleton bounds give the individual complementary factors, and the full-set bound gives the total relation. For $\ell_i=L$ this is precisely \cite[(1.4), Theorem~1.1 and Remark~5.4]{BO} with composition $a$ and partition $(L^{\lfloor m/L\rfloor},m\bmod L)$, omitting or appending zeros as needed. Here polynomial degrees are half the cohomological degrees. For unequal lengths the bound can depend on the individual members of $I$ even after $|I|$ and $a_I$ are fixed.
\end{remark}

\section{A basis from row prefixes}\label{sec:prefix}

Fix $d,m\ge 1$. Let $B$ be a commutative ring and let
\[
 f(X)=X^m+c_1X^{m-1}+\cdots+c_m,\qquad W=B[X]/(f).
\]
Write $S$ for multiplication by $X$ on $W$, and put
\[
 V=(W^*)^{\oplus d},\qquad T=(S^*)^{\oplus d},\qquad E=\bigwedge^m V.
\]
Call the copies of $W^*$ rows. In each row the positions $0,\ldots,m-1$
index the basis dual to $1,X,\ldots,X^{m-1}$. Order the basis first by
row and then by position. At $f=X^m$ the operator $T$ lowers positions
by one and kills position zero. For an $m$-element set $S'$ of labeled
positions write $p_{S'}$ for its Pl\"ucker coordinate.

Consider the endomorphism polynomial and the homogeneous algebra
\begin{equation}\label{eq:prefix-ring}
 \begin{aligned}
 L(t)&=\bigwedge^m(1+tT)-P_f(t)\operatorname{id}_E,\\
 A(f)&=\operatorname{Sym}_B(E^*)/
 \bigl(I_{\rm Pl},\ \text{rows of }[t^j]L(t),\ 1\le j\le m\bigr).
 \end{aligned}
\end{equation}
Each row is a linear form on $E$. We take the full ordinary Pl\"ucker
ideal and work throughout with the homogeneous quotient as presented.
The universal coefficient ring is $B_0=\mathbb Z[c_1,\ldots,c_m]$.
We call this the one-sided model. In the nilpotent case every row
has room for all $m$ positions of a single column.

\subsection{The indexing rule}

In degree $r\ge 1$ consider a matrix $A=(a_{ic})$ of nonnegative
integers with $d$ rows and $r$ columns, every column having sum $m$. Set
$s_{ic}=\sum_{j\le i}a_{jc}$, with $s_{0c}=0$. Require
\begin{equation}\label{eq:prefix-ineq}
 s_{ic}\ge s_{i,c+1}\qquad(1\le i\le d,\ 1\le c<r).
\end{equation}
The number of available positions in cell $(i,c)$ is
\begin{equation}\label{eq:prefix-capacity}
 n_{i1}=m-s_{i-1,1},\qquad
 n_{ic}=s_{i,c-1}-s_{i-1,c}\quad(c>1).
\end{equation}
Thus $a_{ic}\le n_{ic}\le m$. Choose any $a_{ic}$ distinct positions
in $\{0,\ldots,n_{ic}-1\}$ for that cell. In column $c$ their union,
with row labels retained, is denoted by $S_c$. We call the resulting
sequence of columns standard.

\begin{theorem}\label{thm:prefix}
Over $B_0$, for each $r\ge1$, the products
\begin{equation}\label{eq:prefix-monomials}
                         p_{S_1}\cdots p_{S_r}
\end{equation}
indexed by standard sequences form a basis of $A(f)_r$.
They are distinct as commutative monomials. The basis persists under
every homomorphism $B_0\to B$. For $B\ne0$ we have
\[
                  \operatorname{rank}_B A(f)_r
                    =\binom{d+r-1}{r}^{m}.
\]
In degree zero the basis consists of $1$. For $f=X^m$ give a position
$j$ in row $i$ weight $x_iq^j$, and a coordinate the product of the
weights of its positions. The multigraded Hilbert polynomial of the
degree $r$ piece is
\begin{equation}\label{eq:prefix-hilbert}
 \sum_{A}
 \left(\prod_i x_i^{\sum_c a_{ic}}\right)
 q^{\sum_{i,c}\binom{a_{ic}}{2}}
 \prod_{i,c}\genfrac{[}{]}{0pt}{}{n_{ic}}{a_{ic}}_{\!q},
\end{equation}
where the sum uses \eqref{eq:prefix-ineq} and the brackets are Gaussian
binomial coefficients.
\end{theorem}

We first bound the dimension of the dual of \eqref{eq:prefix-ring}
over an algebraically closed field $k$ of arbitrary characteristic.
The key is to keep a whole prefix of rows while projecting onto
prescribed occupations in its complement. The resulting bounds are
degrees of polynomials for a two-color action. They will supply the
capacities in \eqref{eq:prefix-capacity}.

\subsection{Root subgroups on the tensor factors}

Write $K=\bigcap_{j=1}^m\ker [t^j]L(t)$. Let $C_r$ be the dual of the
degree $r$ part of the ordinary Pl\"ucker algebra. Dualizing the
surjection from $(E^*)^{\otimes r}$ to the symmetric power embeds
$C_r$ in $E^{\otimes r}$. In particular, a product of coordinates
reads a single ordered tensor coordinate, with no factorial. We have
\begin{equation}\label{eq:prefix-dual}
               U_r:=A(f)_r^*=C_r\cap K^{\otimes r}.
\end{equation}
Indeed, pairing a defining linear form times $r-1$ arbitrary
coordinates with a tensor imposes the kernel condition in one slot.
The symmetry of the tensor imposes it in every slot. Splitting off a
complement to $K$ over $k$ gives the intersection in
\eqref{eq:prefix-dual}.

Give slot $c$ color $c$. Wedging the slots in color order identifies
$E^{\otimes r}$ with the summand of
$\bigwedge^{rm}(V\otimes k^r)$ having $m$ entries of each color.
Operators that mix colors act on the whole exterior power. The
constant group $\mathrm{GL}_r$ acts on $C_r$ by $\det^m$. Indeed
$C_r$ is spanned by $\xi^{\otimes r}$ with $\xi$ decomposable, since
evaluation on the ordinary Grassmann cone detects its coordinate
ring over $k$. For $\xi$ spanning $\bigwedge^m P$ the corresponding
wedge lies in $\det(P\otimes k^r)$.

For clarity, one can check the positive root assertion directly in
the full Pl\"ucker ideal. For adjacent colors the coefficient of
$z^j$ in $1+zE_{c,c+1}$ acting on the exterior power transfers $j$
entries to the left. For target sets $I,J$ of sizes $m+j,m-j$ the
corresponding quadratic form is
\[
 \sum_{\substack{D\subseteq I\setminus J\\ |D|=j}}
 \epsilon(I\setminus D,D)\epsilon(D,J)\,
 p_{I\setminus D}p_{D\cup J}.
\]
Here $\epsilon(H,H')$ is the sign of sorting the concatenation of
the two increasing lists. The first sorting inserts the transferred
entries in the left slot, and the second separates them from the
right slot. For $j>0$ this form vanishes identically on maximal minors
of a generic frame, since the shear fixes the wedge of the two copies
of that frame. Thus these are integral Pl\"ucker relations for
\emph{all} transfer sizes. The argument does not truncate the shear
to its coefficient of degree one.

Let $H_r$ consist of the vectors in this color summand on which the
constant group acts by $\det^m$ and on which $D_c(t)$, acting by
$1+tT$ in color $c$ alone, acts by $P_f(t)$ for each $c$. These
conditions are polynomial identities. We have $U_r\subseteq H_r$.
For a pair of colors $c<e$ write $u_+(b)$ for the elementary upper
shear with entry $b$ in position $(c,e)$, where $b$ is a polynomial
in $T$. Use $u_-(b)$ for the opposite shear. Every $v\in H_r$ satisfies
\begin{equation}\label{eq:prefix-root}
                       u_+(b)v=v\qquad (b\in k[T]).
\end{equation}
In fact the constant shears fix $v$. In the formal parameter $u$ the
operator $D_c(u)$ is invertible, with eigenvalue $P_f(u)$ a unit on
the line of a nonzero $v$. The identity
\[
 D_c(u)u_+(zT^j)D_c(u)^{-1}u_+(-zT^j)=u_+(uzT^{j+1})
\]
cancels the two scalar factors. Starting at $j=0$ and comparing the
coefficients of $(uz)^a$ proves invariance for the next power with
an indeterminate scalar. Additivity of the shear parameter gives
\eqref{eq:prefix-root} with independent coefficients of $b$. We can
therefore substitute power series for these coefficients.

\subsection{Projection onto the suffix}

Decompose the color summand by the number of entries in every
row and color. Order its matrices lexicographically, reading rows
$d,d-1,\ldots,1$ and within a row colors $1,\ldots,r$. For a nonzero
$v\in H_r$ let $A$ be its first nonzero matrix and $v_A$ the
corresponding component. Fix $i$ and two adjacent colors $c,c+1$.
Project $v$ onto the occupations of $A$ in rows $i+1,\ldots,d$
\emph{only}, obtaining $w$. This vector is nonzero, and the numbers
in each color in rows $1,\ldots,i$ are fixed, equal to $s_{ic}$ in
color $c$.

The positive shears of \eqref{eq:prefix-root} restricted to the first
$i$ rows fix $w$. Indeed each transfer stays within a row. If a term
reaches the prescribed suffix by a nonempty transfer there, take the
largest row index of such a transfer. In that row the source has
fewer entries of color $c$ than $A$, with all earlier colors
unchanged. All larger row indices agree with $A$. The source
therefore precedes $A$ and has zero component in $v$. For a source
with the prescribed suffix only the identity term on that suffix
can preserve it. Projecting \eqref{eq:prefix-root} now proves the
claim. This reasoning requires retaining every prefix component
of $w$.

In the next two identities the operators act on the prefix only.
Put $l=s_{ic}-s_{i,c+1}$,
$h(a)=\operatorname{diag}(a,a^{-1})$ on the color pair, and
$J_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
For scalar $a$ the weight of $w$ under $h(a)$ is $a^l$. In Laurent
polynomials the identities
\[
 u_-(z)=u_+(z^{-1})h(z^{-1})J_0u_+(z^{-1}),\qquad
 u_-(z)w=z^l u_+(z^{-1})J_0w
\]
follow by multiplication and the interchange of the two weights by
$J_0$. The left side of the second identity is polynomial with
nonzero constant term $w$. Hence $l\ge0$ and its degree is at most
$l$. This proves \eqref{eq:prefix-ineq} for $A$.

Set $b=1+zT$ and work over $k[T][[z]]$. Gaussian elimination gives
\[
                 u_+(T)u_-(z)=u_-(z/b)h(b)u_+(T/b).
\]
The last factor fixes $w$ by the full parameter identity. Project
onto the component in which the prefix still has $s_{ic}$ entries
of color $c$. Each nonidentity transfer in the negative shear
decreases this number, so the projected right side on $w$ is
$h(b)w$. The left side on $w$ has degree at most $l$. The diagonal
factor preserves each cell occupation. Projecting now to $A$ gives
\begin{equation}\label{eq:prefix-bound}
             \deg_z h^{\le i}(1+zT)v_A\le s_{ic}-s_{i,c+1},
\end{equation}
where the superscript indicates the rows acted on. The projections
use the exterior-power direct sum by actual counts in the two
colors. They work unchanged in small characteristic.

\subsection{The algebra of a first component}

Apply Lemma~\ref{lem:factor} to the dual of each cell. The dual of
the summand of matrix $A$ is thereby identified, as a vector space,
with
\[
             \mathcal D_A=\bigotimes_{i,c}\mathcal F_{a_{ic}}(f).
\]
Write $F_{ic}$ for the chosen monic factor of degree $a_{ic}$ and
$P_{ic}=P_{F_{ic}}$. Define $B_A$ to be the quotient of $\mathcal D_A$
by the coefficient equations
\begin{equation}\label{eq:prefix-quot}
 \begin{aligned}
 \prod_i P_{ic}(z)&=P_f(z) &&(1\le c\le r),\\
 Q_{ic}(z)&=\frac{\prod_{j\le i} P_{jc}(z)}
                  {\prod_{j\le i} P_{j,c+1}(z)},&
 [z^a]Q_{ic}(z)&=0\quad(a>s_{ic}-s_{i,c+1},\ c<r).
 \end{aligned}
\end{equation}
The fractions are power series with constant term $1$. Under
Lemma~\ref{lem:factor} the transpose of each inverse operator acts
by the reciprocal series, since transposition commutes with inversion.
Thus the single-color equations and \eqref{eq:prefix-bound} say that
$v_A$ annihilates the displayed relations times every element of
$\mathcal D_A$. This gives the multiplication ideal of the relations.
More precisely, filter $H_r$ by vanishing of all components preceding
$A$, and denote the quotient by the next step by
$\operatorname{gr}_A H_r$. Projection to $A$ gives
\begin{equation}\label{eq:prefix-gr}
               \operatorname{gr}_A H_r\ \lhook\joinrel\longrightarrow\
                              B_A^* .
\end{equation}
For a matrix violating \eqref{eq:prefix-ineq} the associated graded
piece is zero. When $r=1$ there are no pairs of colors and only the first
line of \eqref{eq:prefix-quot} is imposed.

We describe $B_A$ by successive monic factorizations. Reverse
$Q_{ic}$ in its \emph{specified} degree $l=s_{ic}-s_{i,c+1}$, even
when its actual degree is smaller, to obtain the monic polynomial
$G_{ic}(X)=X^lQ_{ic}(-1/X)$. The first column is an ordered
factorization $\prod_i F_{i1}=f$. For each $c<r$ proceed down the
next column by
\begin{equation}\label{eq:prefix-tower}
 G_{0,c}=1,\qquad
 G_{i-1,c}F_{ic}=F_{i,c+1}G_{ic}\quad(1\le i\le d).
\end{equation}
The last cofactor $G_{d,c}$ is monic of degree zero, hence $1$.
These equations follow from the ratios in \eqref{eq:prefix-quot}.
Conversely, multiplying the first $i$ equations in a column and
cancelling the intermediate monic factors gives
\[
            \prod_{j\le i}F_{jc}
               =G_{ic}\prod_{j\le i}F_{j,c+1}.
\]
At $i=d$ this gives the product $f$ in the next column, so that
every cell factor divides $f$. The same identities recover the
ratios and the unique cofactors. Cancellation is valid over any
coefficient ring because a monic polynomial is a nonzerodivisor.
This proves the equivalence of the coefficient presentations over
arbitrary test rings.

The step for cell $(i,c)$ chooses a factor of degree $a_{ic}$ in a
monic polynomial of degree $n_{ic}$. In the first column it is the
remaining factor of $f$. In the next column the degree on the left
of \eqref{eq:prefix-tower} is
$s_{i-1,c}-s_{i-1,c+1}+a_{ic}=n_{i,c+1}$. Lemma~\ref{lem:factor}
at each step gives a basis of products of rectangular Schur classes
and
\[
                  N_A:=\dim_k B_A=\prod_{i,c}\binom{n_{ic}}{a_{ic}} .
\]
To sum these numbers let each of $m$ distinct labels choose a weakly
increasing sequence of $r$ row indices in $\{1,\ldots,d\}$. Allocate
the labels a column at a time, going down the rows of each column.
In the first column every unused label is available. In column $c>1$
the available labels for row $i$ are those in rows at most $i$ of
column $c-1$ that have yet to be used in column $c$. There are
exactly $n_{ic}$ of them. The choices with matrix $A$ are therefore
counted by $N_A$. It follows that
\begin{equation}\label{eq:prefix-count}
       \dim_k U_r\le\dim_k H_r\le \sum_A N_A
                           =\binom{d+r-1}{r}^{m}.
\end{equation}

\subsection{Colliding roots and the integral basis}

For $f$ with distinct roots the eigenspaces of $T$ have dimension
$d$, one for each root. Choose one vector in each eigenspace and
wedge the $m$ vectors in a fixed order. This wedge satisfies the
equations in \eqref{eq:prefix-ring}. In an eigenbasis the restricted
coordinates include every product of one variable from each of the
$m$ groups of $d$ variables. Their products of degree $r$ span all
polynomials of multidegree $(r,\ldots,r)$, since the $r$ variables
from each group can be distributed among the $r$ factors. This gives
a lower bound equal to the last term of \eqref{eq:prefix-count}.

In each degree the relations are the rows of a finite matrix
polynomial in $c_1,\ldots,c_m$. Over the given algebraically closed
field the locus of distinct roots is dense in this coefficient
space. All minors exceeding the rank bound just obtained vanish
there, hence vanish identically. The same dimension lower bound
holds for every $f$, including arbitrary root collisions. This
argument applies separately in every characteristic. We conclude
that $U_r=H_r$ and that every injection \eqref{eq:prefix-gr} is an
isomorphism. This dimension argument concerns the equation algebra.
We address the geometry of its cone below.

By Lemma~\ref{lem:factor}, the Schur basis at cell $(i,c)$ corresponds
to the increasing $a_{ic}$-tuples of positions less than $n_{ic}$.
In passing from color, row, position order to row, color, position
order the wedge acquires the sign
\[
                       (-1)^{\sum_{i<j,\ c>e}a_{ic}a_{je}},
\]
independent of the positions within the cells. Consequently the
coordinates in \eqref{eq:prefix-monomials} at $A$ evaluate the
leading functional in $B_A^*$ on the product basis of $B_A$, up to this common sign. They
separate all of $U_r$ as $A$ varies. Indeed the first nonzero
component of any nonzero vector is detected by one of these
coordinates. The number of indexed products equals $\dim_k U_r$,
so they are a basis and no two products coincide.

Over $B_0$ map the free module on those products to $A(f)_r$ by the
indicated monomials. Its finite cokernel vanishes over the algebraic
closure of every residue field and hence vanishes by Nakayama's
lemma. Its kernel vanishes over the fraction field and is contained
in a free module over the domain $B_0$, so it too is zero. The
presentation \eqref{eq:prefix-ring} commutes with arbitrary base
change. This proves the basis assertion for every $B$. For $f=X^m$
the relations are homogeneous in the row counts and total position
sum. Choosing $a$ increasing positions below $n$ contributes
$q^{\binom a2}\genfrac{[}{]}{0pt}{}{n}{a}_{q}$ by subtracting
$0,1,\ldots,a-1$ from the chosen positions. This proves
\eqref{eq:prefix-hilbert} and completes the proof of
Theorem~\ref{thm:prefix}.

We record a triangularity consequence for use in straightening.
Given any ordered sequence of columns of matrix $A$, its coordinate
product expands in the basis using only matrices $\le A$. For the
terms of matrix $A$ itself, the coefficients are the expansion of
the cell Schur product in the relative bases of
\eqref{eq:prefix-tower}. Indeed over the algebraic closure of the
fraction field the coordinate annihilates vectors whose first
component is later than $A$. The selected coordinates through $A$
form a basis of this annihilator by the filtered dimensions.
Restriction to the graded piece at $A$ gives the assertion on the
coefficients, since the sorting sign there is common. If $A$ fails
\eqref{eq:prefix-ineq}, there is no term of that matrix. Both
expansions, in the monomial basis and in the factor tower, have
coefficients in $B_0$ by freeness. Thus the comparisons descend to
$B_0$ and persist under every specialization.

\section{The companion chart and quadratic straightening}\label{sec:chart}

\subsection{A regular Pl\"ucker coordinate}

Let $\Delta$ be the coordinate using all $m$ positions in row $1$.
The prefix basis controls multiplication by $\Delta$ even at the
vertex of the cone.

\begin{proposition}\label{prop:chart}
For any nonzero commutative ring $B$ and monic $f$ of degree $m$
multiplication by $\Delta$ is a split injection of $B$-modules in
each degree. There are maps
\begin{equation}\label{eq:prefix-chart}
 A(f)\ \lhook\joinrel\longrightarrow\ A(f)[\Delta^{-1}]
  \ \simeq\ B[\Delta^{\pm1},y_{ij}\mid 2\le i\le d,\ 0\le j<m].
\end{equation}
In particular $A(f)$ is a domain if $B$ is a domain, and is reduced
if $B$ is reduced. Over a field the cone is geometrically integral.
\end{proposition}

\begin{proof}
Prepend the column of $\Delta$ to a standard sequence. Every nonempty
row prefix of the new column has size $m$. Hence the old first column
retains exactly its former capacities and the later ones are
unchanged. Distinct basis elements go to distinct basis elements,
also from degree zero. This gives the split injections and the first
map in \eqref{eq:prefix-chart}.

On the ordinary Grassmann chart normalize the first block of the
frame to the identity and write $F$ for the vertical concatenation
of $I_m,Y_2,\ldots,Y_d$. The cone chart retains the independent
invertible scale $\Delta$. In fact the normalized entries are signed
single-replacement coordinates divided by $\Delta$, and every coordinate
is $\Delta$ times the corresponding minor of $F$. Let $C$ be the
matrix of $S^*$ on a row. Then
\[
 TF-FC=
 \begin{pmatrix}
 0\\ CY_2-Y_2C\\ \vdots\\ CY_d-Y_dC
 \end{pmatrix}.
\]
Complete the frame by the standard vectors in the last $d-1$ blocks.
As in Lemma~\ref{lem:frame}, the first-order wedge coefficients with
one complementary vector give every entry on the right up to sign.
Conversely, modulo these entries $TF=FC$ and all the wedge equations
follow from $\det(1+tC)=P_f(t)$. This proves equality of the chart
ideals over the coefficient ring.

Transposition identifies the commutant of $C$ with the endomorphisms
of $W$ commuting with multiplication by $X$. Such an endomorphism
is multiplication by the image of $1$, whose $m$ coefficients are
free. This construction and its inverse work over every $B$-algebra.
Taking these coefficients for each $Y_i$ gives the second map in
\eqref{eq:prefix-chart}. The assertions on domains and reduced rings
follow from the injection. Applying the result after every extension
of a field proves geometric integrality.
\end{proof}

\subsection{Forbidden columns and pairs}

For a column $S$ let $S_i$ be its positions in row $i$, put
$a_i(S)=|S_i|$, $s_i(S)=\sum_{j\le i}a_j(S)$, and set $s_0(S)=0$.
Its type is $\tau(S)=(a_d(S),\ldots,a_1(S))$, ordered
lexicographically. The lowest column of a type takes positions
$0,\ldots,a_i(S)-1$ in each row. A column is admissible if
$j<m-s_{i-1}(S)$ for every $j\in S_i$ in every row.
For admissible columns $S,T'$ the order $(S,T')$ is allowed if
\[
 s_i(S)\ge s_i(T'),\qquad
 j<s_i(S)-s_{i-1}(T')\quad(j\in T'_i)
\]
for every $i$. A pair is allowed if some ordering is allowed.

\begin{lemma}\label{lem:prefix-pairs}
A monomial is standard if and only if each column is admissible and
each pair of factors is allowed, including pairs of repeated factors.
\end{lemma}

\begin{proof}
Deleting columns from a standard sequence can only increase the
capacities of the retained columns. Conversely, whenever prefix
dominance holds for distinct types, take the largest row index $i$
where their occupations differ. Then $s_i(S)=s_i(T')$ since the
column sums agree, and $s_{i-1}(S)\ge s_{i-1}(T')$. It follows that
$a_i(S)<a_i(T')$, so $\tau(S)<\tau(T')$. For equal types the second
column has capacity exactly $a_i(T')$ in each row and must be the
lowest column. Thus in each type at most one factor can be above
the lowest column. Sort the factors by increasing type, putting that
exceptional factor first within its type. The first column is
admissible and every adjacent pair is allowed in this order. These
are exactly the standard sequence conditions.
\end{proof}

\subsection{The term order}

Regard the $c_i$ as coefficients. Compare first the ordinary degree,
smaller degrees first. At fixed degree sort the factors by increasing
type and compare the resulting matrices $A(M)$ in the row order used
for \eqref{eq:prefix-gr}. This sorting gives the least matrix among
all orderings of the factors. Indeed one first sorts the last row,
then sorts the preceding row inside each tie, and continues.

To see that the comparison is compatible with multiplication, for
$b=1,\ldots,d$ list all length $b$ prefixes of types in increasing
lexicographic order and record the negative multiplicity of each
prefix among the factors. Compare these lists lexicographically,
starting with $b=1$. Once the counts at length $b-1$ agree, the
corresponding groups have equal sizes. In the first group where the
subgroup sizes differ, more copies of the first differing subprefix
give a smaller sorted row. This proves equivalence with the matrix
comparison. All these counts are additive.

For equal matrices visit the types in \emph{decreasing} order. For
each type $\tau$ compare, before passing to the next type, the tuple
\[
 \left(-b_\tau(M),\
       \sum_{\tau(S)=\tau}\ \sum_{j\in S_d} j,\ \ldots,\
       \sum_{\tau(S)=\tau}\ \sum_{j\in S_1} j\right),
\]
where $b_\tau(M)$ counts the lowest factors of type $\tau$ and every
sum counts multiplicities in $M$. Finish with any fixed lexicographic
order on exponent vectors. These further statistics are additive.
Degree comes first and each degree is finite, so this is a monomial
well-order.

\begin{theorem}\label{thm:groebner}
For every inadmissible variable and every forbidden pair of
individually admissible variables, let $M$ be the corresponding
monomial. Write $[M]$ for its unique standard expansion from
Theorem~\ref{thm:prefix}. The polynomials
\[
                              M-[M]
\]
form a monic Gr\"obner basis of the ideal in \eqref{eq:prefix-ring}
over $B_0$, with leading monomials $M$. This holds after any
specialization to a nonzero commutative ring. Eliminating the
inadmissible variables gives a quadratic Gr\"obner presentation in
the remaining variables.
\end{theorem}

\begin{proof}
Read $M$ in the sorted order. By triangularity at the end of
Section~\ref{sec:prefix} every term of $[M]$ has matrix at most
$A(M)$. For equal matrices use the factor tower. At a step choosing
a degree $a$ factor of a monic polynomial of degree $n$, assign
filtration degree zero to coefficients from preceding steps. A Schur
class of width greater than $n-a$ expands in classes of strictly
smaller area at that step. Indeed for $j>n-a$ the coefficient relation
from the complementary factor expresses the complete symmetric
function $h_j$ in lower degrees in the current roots. Every entry
in the first row of the Jacobi--Trudi determinant is then subject
to such a reduction. Iteration gives the assertion. For a product,
start with the last cell outside its rectangle in tower order.
All later cells already belong to their relative bases and stay
unchanged. The coefficients introduced at this step involve only
earlier cells. The position sum in the changed cell differs from
its Schur area by the fixed $\binom a2$.

An inadmissible column is above the lowest one of its type. A term
of the same matrix either becomes the lowest or has a strictly
smaller position sum in the last offending row, with higher rows
unchanged. In either case the term decreases.

For a forbidden pair of distinct types there can be terms of the
same matrix only when prefix dominance holds in sorted order. The
first column is admissible, so the last offending cell belongs to
the second, larger type. That column was above the lowest one,
since prefix dominance permits the lowest choice. Either it becomes
lowest or the position sum decreases in the last offending row with
higher rows unchanged. All comparisons for this larger type precede
any comparison for the first column.

For a forbidden pair of equal type neither factor was lowest, since
a lowest factor could have been placed second. Every standard term
of that matrix has a lowest factor. Thus its negative count is
strictly smaller. This also handles forbidden squares.

These cases prove strict decrease of every term of $[M]$. The
relations are monic, so reduction terminates without division of
coefficients. By Lemma~\ref{lem:prefix-pairs} the irreducible
monomials are precisely the basis of Theorem~\ref{thm:prefix}.
A remainder representing zero has all coefficients zero, proving
the Gr\"obner assertion over the universal ring and after every
stated base change. Each standard expansion uses only admissible
variables. Restricting the order to their polynomial ring therefore
leaves the quadratic reductions and the same normal forms.
\end{proof}

\section{Two linear sections of a larger cone}\label{sec:cuts}

We return to nilpotent $T$. An integer window $(c,b]$ has ordered basis $e_j$ for $c<j\le b$ and operator
\[
                Te_j=e_{j-d},\qquad e_i=0\quad(i\le c).
\]
The number of chosen vectors in the exterior power will be called the number of particles. The special case $(0,D]$ with $m$ particles realizes exactly the partitions with $d$ positive parts differing by at most one, in the order obtained by reading residue classes $1,\ldots,d$. Throughout this section $1\le d\le D$ and the ground field is algebraically closed. The identities of linear sections below also descend to the original field.

\begin{lemma}\label{lem:bottom}
In a window with $M\ge1$ particles and $b-c\ge dM$, restriction to the first $dM$ positions induces an isomorphism of the original homogeneous quotient onto the one-sided algebra $A(X^M)$ with $d$ rows.
\end{lemma}
\begin{proof}
In each occupancy of degree one all chain lengths are at least $M$. In \eqref{eq:block} we have $P_i\prod_{j\ne i}P_j=X^M$. Thus $Q_i$ must be $X^{\ell_i-M}\prod_{j\ne i}P_j$, by monic cancellation. This identifies the coefficient ring with the one for lengths all equal to $M$. A coordinate using a position at least $M$ in a chain corresponds by Lemma~\ref{lem:factor} to a Schur class of width greater than $M-a_i$. It vanishes, since for $P_i\mid X^M$ the complete symmetric functions above that width vanish and Jacobi--Trudi applies. Hence every extra coordinate is itself in the linear row space. After setting these coordinates to zero the shuffle equations restrict to the smaller ones, as the lower subspace is stable. The ordinary Pl\"ucker ideals restrict onto each other by projection to that subspace and inclusion, both of which preserve decomposable wedges or send them to zero.
\end{proof}

Suppose $1\le m<D$, put $n=D-m$, and choose integers $a,b\ge0$ such that
\begin{equation}\label{eq:room}
 b\ge\max(D,dm),\qquad D+a\ge dn,\qquad a+b\ge d(m+a).
\end{equation}
First enlarge $a$, then $b$. In the large window $(-a,b]$ take $m+a$ particles. Denote its equation ring by $A_{\rm big,k}$ and that of $(0,D]$ with $m$ particles by $A_{\rm win,k}$. In the large exterior space let $F_-$ be the coordinate subspace spanned by indices containing every position of $(-a,0]$. Let $F_+$ be spanned by indices containing no position above $D$. Their intersection is the small exterior space after wedging with the entire lower tail.

\begin{proposition}\label{prop:cuts}
Quotienting $A_{\rm big,k}$ by the linear forms in $F_-^\perp$, in $F_+^\perp$, or in their sum gives respectively the original equation rings for
\[
 ((0,b],m),\qquad ((-a,D],m+a),\qquad ((0,D],m).
\]
Reflection of the complementary indices identifies the second with the ring for $((0,D+a],n)$. The large ring and the first two quotients are coordinate rings of geometrically integral cones.
\end{proposition}

\begin{proof}
For any of these three restrictions, write $i$ for the linear inclusion of exterior spaces, adjoining the full lower tail when required. A left inverse $p$ first projects away any excluded upper positions before taking exterior powers, then contracts successively by the dual basis vectors of the adjoined tail, with signs chosen so that $pi=1$. Its image belongs to the smaller exterior space, as is seen on coordinate wedges. Each contraction takes a decomposable wedge to a decomposable wedge or to zero, by using a basis adapted to the kernel of the covector. Thus both $i$ and $p$ preserve the ordinary cones. In particular
\[
                     i^* I_{\rm Pl,big}= I_{\rm Pl,small}.
\]
For the reverse inclusion lift a relation $q$ to $q\circ p$ and use the ordinary homogeneous vanishing ideal of the Grassmann cone. The restriction on polynomial rings is surjective with kernel generated by the annihilator of the smaller exterior space.

The lower tail is stable with determinant one under $1+zT$. Any contribution from above into that tail vanishes when wedged with it. The upper cut is stable. Consequently, with exterior degrees denoted by $M_b,M_s$,
\[
 \bigl(\bigwedge\nolimits^{M_b}(1+zT_{\rm big})\bigr)i
       =i\bigl(\bigwedge\nolimits^{M_s}(1+zT_{\rm small})\bigr).
\]
Surjectivity of the dual of $i$ gives exactly the smaller row space. Finally $(F_-\cap F_+)^\perp=F_-^\perp+F_+^\perp$. This proves the three quotient identities before any saturation.

For the second quotient let $C$ be the volume identification with the complementary exterior power of the dual followed by $\rho(e_j^*)=e'_{D+1-j}$. For $g=1+zT$ the following is an identity on the entire exterior space, by the perfect wedge pairing,
\[
 C\bigwedge\nolimits^{m+a}g
   =\det(g)\bigwedge\nolimits^n(\rho g^{-\mathrm t}\rho^{-1})C
   =Q^{-1}C,\qquad Q=\bigwedge\nolimits^n(1+zT').
\]
Here $T'=\rho T^{\mathrm t}\rho^{-1}$ is again the downward shift and $\det(g)=1$. Both $Q$ and $Q^{-1}$ are polynomial matrices. The two identities
\[
          Q^{-1}-1=-Q^{-1}(Q-1),\qquad
          Q-1=-Q(Q^{-1}-1)
\]
give equality of the spans of all coefficient rows. The map $C$ preserves ordinary decomposability in both directions. This proves the reflected identification of the full ideals. Now \eqref{eq:room}, Lemma~\ref{lem:bottom} and Proposition~\ref{prop:chart} apply to the large window and both individual sections.
\end{proof}

When $m=0$ or $m=D$ the ring is a polynomial ring in one coordinate. When $d=1$ and $m>0$, Lemma~\ref{lem:bottom} and Theorem~\ref{thm:prefix} give the same conclusion, also over $\mathbb Z$ by the degreewise rank argument of Corollary~\ref{cor:affine-integral} below. We henceforth assume $d\ge2$ and $0<m<D$.

\section{Three cones in one affine Schubert embedding}\label{sec:affine}

We keep the windows of Proposition~\ref{prop:cuts}, with $d\geq 2$ and
$0<m<D$. In this section $k$ is algebraically closed, of arbitrary
characteristic. We identify the large cone and its two one-sided sections
in a single representation. The linear embedding in this assertion matters.
An identification of the three abstract projective varieties would give
no information about the sum of their homogeneous ideals.

\subsection{Diagrams and real roots}

Put $L_c=\mathbb Z_{\leq c}$. A diagram is a set $J\subset\mathbb Z$
with finite symmetric difference from $L_0$. Its charge is
\[
 h(J)=\#(J\setminus L_0)-\#(L_0\setminus J).
\]
We call it stable if $J-d\subseteq J$. For each $h$ let
$\mathcal F_{h,\mathbb Z}$ be free on the symbols $e_J$ of charge $h$,
written as semi-infinite wedges in increasing order. A window $(c,b]$
with $M$ particles embeds in this lattice by adjoining the full tail
$L_c$ to each wedge index. Its charge is $h=c+M$. All the vector spaces
used below for individual Schubert varieties lie in finite windows.

Use the simply connected root datum of type $A_{d-1}^{(1)}$, the
positive Borel $B$, and the fundamental weight
$\lambda_h=\Lambda_{h\bmod d}$. On each charge summand we normalize
the loop derivation $t\partial_t$ to have eigenvalue zero on the
vacuum $e_{L_h}$. This additive normalization leaves the derived
algebra and the real root actions unchanged. We recall the conventions of
\cite[pp.~2--4]{KLMW} and \cite[\S\S3.1--3.4]{CFL}.
The simple reflection $s_i$ interchanges the positions $t,t+1$
simultaneously for all $t\equiv i\pmod d$. The stable diagrams of
charge $h$ are the translates of $L_h$ by the affine Weyl group.
They index its cosets modulo the stabilizer of $\lambda_h$.
Indeed, the simple reflections other than $s_{h\bmod d}$ fix $L_h$,
and in the complex wedge realization $e_J$ for a stable $J$ is the
extremal vector of the corresponding weight. We use the Bruhat order
$\leq_B$ on the minimal coset representatives.

Let $V_{\mathbb Z}(\lambda_h)$ be the Kostant lattice generated by a
highest weight vector $v_{\lambda_h}$ in the complex highest weight
module, and write $V_k(\lambda_h)=k\otimes_{\mathbb Z}V_{\mathbb Z}(\lambda_h)$.
For a stable diagram $J$ let $v_J$ be the integral extremal vector
of \cite[\S12.2, (20)]{CFL}. In $V_k(\lambda_h)$ put
\[
 D_J(\lambda_h)=\langle Bv_J\rangle_k,\qquad
 X_J=\overline{B[v_J]}\ \subseteq\ \mathbb P(D_J(\lambda_h)).
\]
Thus $D_J(\lambda_h)$ is a finite-dimensional Demazure module.
Write $\widehat X_J$ for the affine cone. We use two facts from
\cite[\S\S3.3--3.4]{CFL}. Containment of Schubert varieties is
equivalent to Bruhat comparison, and the cell $B[v_J]$ is parametrized
by a finite ordered product of positive real root groups. In particular,
the cell is also the orbit of $[v_J]$ under all finite products of
positive real root elements.

\begin{lemma}\label{lem:affine-lattice}
The complex wedge realization with $v_{\lambda_h}\mapsto e_{L_h}$
induces a map of lattices
\[
 \iota_{\mathbb Z}\colon V_{\mathbb Z}(\lambda_h)
                 \longrightarrow \mathcal F_{h,\mathbb Z}.
\]
It sends $v_J$ to $\pm e_J$. After any change of scalars it intertwines
the positive real root groups with the exterior actions of
\begin{equation}\label{eq:affine-roots}
 x_{p,q}(y)=1+y\sum_{j\in\mathbb Z}E_{p+jd,q+jd},
 \qquad p<q,\qquad p\not\equiv q\pmod d,
\end{equation}
up to a choice of sign for each root parameter. Simultaneous translation
of $p,q$ by $d$ gives the same group.
\end{lemma}

\begin{proof}
Over $\mathbb C$ the map is the inclusion of the highest weight module
in the wedge space of \cite[pp.~2--3]{KLMW}. For a simple root the
positive and negative elementary transformations act on disjoint
adjacent pairs. On an empty pair they do nothing, and on a fully
occupied pair they act by determinant one. Only finitely many pairs
are singly occupied in any given diagram. The action on that wedge
is therefore polynomial in $y$ with integral coefficients. Over
$\mathbb C$ the coefficient of $y^j$ is the $j$th divided power of
the corresponding Chevalley generator, as follows by taking the
exterior action of the elementary one-parameter group. Thus the
simple divided powers preserve the wedge lattice. This gives the
asserted integral map by the construction of the Kostant lattice.
The polynomial identities for the simple root groups now hold over
every base, with no division in the residue field.

The usual simple Weyl representative, a product of root elements
for $\alpha_i,-\alpha_i,\alpha_i$ with parameters $1,-1,1$,
acts by determinant-one signed
interchanges of the same pairs. It takes each diagram vector to a
signed diagram vector. The extremal weight lattice has rank one
with generator $v_J$ by \cite[\S12.2]{CFL}. A Weyl representative
takes the highest vector to a generator of that lattice, since it
and its inverse act integrally. This proves the assertion about $v_J$.
Conjugating the simple root groups by these representatives gives
all real root groups. The signed permutations commute with translation
by $d$, so the sign on the parameter is constant along a periodic
family of matrix entries. The positive real roots are exactly the families
in \eqref{eq:affine-roots}, by the loop matrix convention of
\cite[pp.~2--3]{KLMW}.

To check that conjugation introduces no central scalar, work first
over $\mathbb C$. The conjugated Chevalley generator lies in a real
root space. Projection of the derived affine algebra to the loop
algebra is injective on this space, since the central kernel has
weight zero. Thus its loop matrix determines the generator, and its
action is the signed periodic off-diagonal operator of
\cite[p.~3]{KLMW}. Exponentiating gives the stated exterior action,
since only finitely many source--target pairs contribute on each diagram.
Equivalently, the two polynomial one-parameter actions have the
same differential and hence agree in characteristic zero. Comparing
their integral coefficients proves the identity after every change
of scalars. These computations also apply to $d=2$.
\end{proof}

We have yet to check injectivity after reduction on the module we
need. For the moment denote by $\mathcal O_J$ the orbit of $[e_J]$
under the matrices \eqref{eq:affine-roots} in the wedge space over $k$.
The map $\iota_k$ is nonzero on every line of $B[v_J]$ and maps this
cell onto $\mathcal O_J$, by the lemma and the real root parametrization.
If $L_c\subseteq J\subseteq L_b$, the orbit stays in the corresponding
window. Indeed all moves decrease the index, and a move across the
lower end meets a full tail. Equivalently, one acts on the quotient
with basis indexed by $(c,b]$. The periodic matrices preserve both
ends of this quotient and commute there with the shift $T$ by $-d$.

\subsection{A comparison of orders}

For a diagram $J$ define $R_J(t)=\#(J\cap(t,\infty))$. At every cut
$t\in\mathbb Z$ we have
\begin{equation}\label{eq:affine-charge}
 R_J(t)-\#(L_t\setminus J)=h(J)-t .
\end{equation}
This follows first at $t=0$ and then by moving the cut one step at a time.

\begin{lemma}\label{lem:affine-order}
For stable diagrams $J,W$ of the same charge $h$,
\[
 J\leq_B W\quad\Longleftrightarrow\quad
 R_J(t)\leq R_W(t)\quad\text{for every }t\in\mathbb Z .
\]
\end{lemma}

\begin{proof}
For necessity we may work over $\mathbb C$, where the wedge map is
injective. If $J\leq_B W$, then $[e_J]$ is in the closure of
$\mathcal O_W$. Every nonzero term in the wedge expansion of a product
of positive real root elements applied to $e_W$ has all its tail
counts bounded by those of $W$. The vanishing of the other coordinates
persists on the closure.

For sufficiency induct on
\[
 \sum_{t\in\mathbb Z}\bigl(R_W(t)-R_{L_h}(t)\bigr).
\]
The summands are nonnegative by \eqref{eq:affine-charge} and vanish
outside a finite interval. If $W=L_h$ the inequalities force $J=L_h$.
Otherwise some adjacent pair in $W$ has occupancy $01$, where the
left digit refers to the smaller position. Let $s$ be the simple
reflection interchanging that pair and all its translates by $d$.
For any stable diagram the two strings of digits at the left and
right positions of these pairs are both initial segments of ones
followed by zeros. Thus the same family cannot contain both $01$ and
$10$. In particular $W'=sW$ has weakly smaller tail counts than $W$,
with a strict decrease at some cut. Let $J'$ be the lower of $J,sJ$
in tail counts, which are comparable by the same argument.

At any cut $t$ where $R_{W'}(t)=R_W(t)-1$, the pair at $t,t+1$ in
$W$ is $01$. If $R_J(t)=R_W(t)$, the inequalities at $t-1$ and
$t+1$ force the same pair $01$ in $J$. Thus $R_{J'}(t)\leq R_{W'}(t)$
at these cuts and also at all unchanged cuts. Induction gives
$J'\leq_B W'$.

For clarity, if left multiplication by $s$ changes a parabolic coset,
it takes its minimal representative $w$ to another minimal representative.
Otherwise $w$ takes some parabolic simple root to a positive root which
$s$ makes negative. This root must be the simple root of $s$, so
$sw=ws_i$ for a parabolic generator $s_i$, contrary to the change
of coset. Distinct cosets related by $s$ are therefore comparable,
and the necessity already proved determines the direction. We have
$W=sW'>_B W'$. If $J=J'$ we are done. In the other case
$J=sJ'>_B J'$. Prepending $s$ to a reduced subword witnessing
$J'\leq_B W'$ gives a reduced subword witnessing $J\leq_B W$,
by the Coxeter subword criterion.
\end{proof}

We henceforth omit the subscript $B$. Define
\[
 H(c,M)=L_c\cup\{c+d,c+2d,\ldots,c+Md\},\qquad
 \Phi_D(J)=\{D+1-j\mid j\in\mathbb Z\setminus J\}.
\]
For stable $J$ of charge $c+M$, with $M\geq0$, we have
\begin{equation}\label{eq:affine-tail}
 J\leq H(c,M)\quad\Longleftrightarrow\quad L_c\subseteq J .
\end{equation}
In fact the inequality at $c$ forces a full tail by
\eqref{eq:affine-charge}. Conversely, once the tail is full, the
$M$ positions above $c$, in increasing order, have $j$th entry at
most $c+jd$. This follows because consecutive occupied positions
have gap at most $d$ by stability. The resulting entrywise bounds
give all the tail inequalities.
The involution $\Phi_D$ preserves stability, changes charge $h$ to
$D-h$, and preserves order between diagrams of equal charge, since
\begin{equation}\label{eq:affine-reflection}
 R_{\Phi_D(J)}(t)=\#(L_{D-t}\setminus J)=D-t-h+R_J(D-t).
\end{equation}

In charge $m$ take
\begin{equation}\label{eq:affine-three}
 \tau=H(-a,m+a),\qquad \kappa=H(0,m),\qquad
 \delta=\Phi_D(H(0,n)).
\end{equation}
The window inequalities ensure that all three contain $L_{-a}$
and are contained in $L_b$. For $\delta$ the lower bound uses
$D+a\geq dn$. Hence $\kappa,\delta\leq\tau$ by
\eqref{eq:affine-tail}. Moreover the finite set of common lower bounds is
\begin{equation}\label{eq:affine-lower}
 \begin{aligned}
 \mathcal L
   &=\{J\mid J\leq\kappa,\ J\leq\delta\}\\
   &=\{J\mid h(J)=m,\ J-d\subseteq J,\ L_0\subseteq J\subseteq L_D\}.
 \end{aligned}
\end{equation}
Indeed the upper cut follows by applying \eqref{eq:affine-tail}
to $\Phi_D(J)$ in charge $n$. The set contains $L_m$.

\subsection{The orbits and their linear spans}

\begin{proposition}\label{prop:affine-embedding}
Put $\lambda=\lambda_m$. The map $\iota_k$ embeds $D_\tau(\lambda)$
linearly in the large window. In this embedding the large cone and its
sections by $F_-$ and $F_+$, with the equations of
Proposition~\ref{prop:cuts}, are respectively
$\widehat X_\tau$, $\widehat X_\kappa$ and $\widehat X_\delta$.
\end{proposition}

\begin{proof}
First consider any window $(c,b]$ with $M>0$ and $b-c\geq dM$.
We claim that the projective variety of stable $M$-planes there is
$\overline{\mathcal O_{H(c,M)}}$. Put $q=c+Md$. Every such plane
lies in $\ker T^M$, the span of positions $(c,q]$, because the
restriction of $T$ to the plane is nilpotent. Consider the open
chart where projection to the chain $c+d,\ldots,c+Md$ is invertible.
This chart contains the coordinate plane of $H(c,M)$ and is dense
by Proposition~\ref{prop:chart}. The inverse image of $e_q$ under
this projection is uniquely of the form
\[
 v=e_q+\sum_{\substack{c<p<q\\p\not\equiv q\pmod d}}y_p e_p .
\]
On $\ker T^M$ the projection is a direct summand projection of
$k[T]$-modules, since this kernel consists of the bottom $M$ levels
of every chain. Hence the vectors
$v,Tv,\ldots,T^{M-1}v$ form a basis of the plane. The product of
$x_{p,q}(y_p)$ over the indicated $p$ sends $e_q$ to $v$ and commutes
with $T$. The factors add the displayed terms independently, as
none has a target in the source residue class. Thus the chart lies
in the orbit. Conversely all positive real root elements preserve
the window and commute with $T$, proving the claim.

Apply this description first to the large window and then to the
one with full lower tail. Adjoining the tail intertwines the positive
root actions, as the action on the added tail has determinant one.
This gives the closures of $\mathcal O_\tau$ and $\mathcal O_\kappa$.
For the empty upper end, use the reversed complement isomorphism
of Proposition~\ref{prop:cuts} between the window $(-a,D]$ and
the window $(0,D+a]$ with $n$ particles. It takes diagram lines
to the lines indexed by $\Phi_D$ in the other charge. Under the
volume pairing a matrix of determinant one acts on the other side
by inverse transpose. After reversal the root element in
\eqref{eq:affine-roots} consequently becomes
\[
 x_{D+1-q,D+1-p}(-y).
\]
Indeed the off-diagonal sum in \eqref{eq:affine-roots} has square
zero, and reversal interchanges the two window boundaries. This
gives a bijection of the positive root families, including after
restriction to the two windows. Since $D+a\geq dn$, the claim in
charge $n$ identifies the original empty-top section with the cone
over $\overline{\mathcal O_\delta}$. The charge change here concerns
the finite exterior spaces only.

It remains to show that the orbit closures just found use the
Schubert embedding over $k$. The image of $D_\tau(\lambda)$ under
$\iota_k$ is the linear span of the cone over
$\overline{\mathcal O_\tau}$, since the cell spans the module and
maps onto the indicated orbit. By Theorem~\ref{thm:prefix},
Proposition~\ref{prop:chart} and the reduction to the bottom $m+a$
levels of each chain, the degree-one coordinate space of this actual
cone has dimension $d^{m+a}$. This is the dimension of its linear
span. On the source side, the dual of $k[\widehat X_\tau]_1$ is
$D_\tau(\lambda)$ by its definition as the span of the orbit.
Its dimension is independent of the characteristic
by \cite[Theorem~7.3]{CFL}, whose degree-one indices depend only
on the weight and Bruhat interval. Over $\mathbb C$ the map is
injective, so the source dimension there, and hence over $k$, is
also $d^{m+a}$. It follows that $\iota_k$ is injective on this
Demazure module in every characteristic.

The inequalities $\kappa,\delta\leq\tau$ place both smaller modules
inside $D_\tau(\lambda)$ by taking spans of Schubert subvarieties.
The common linear embedding therefore identifies all three orbit
closures. Their given cone equations already define reduced cones
by Propositions~\ref{prop:chart} and~\ref{prop:cuts}, so the
identifications hold for the homogeneous coordinate rings. The
dimension argument used only the large one-sided window. It requires
no simplicity assertion about a Weyl module in positive characteristic.
\end{proof}

\section{The intersection of the cone ideals}\label{sec:affine-intersection}

For now let $k$ remain algebraically closed. By
Proposition~\ref{prop:affine-embedding} we may write
\[
 A_{\rm big,k}=A_{\tau,k}=k[\widehat X_\tau].
\]
For $J\leq\tau$ let $I_J$ be the vanishing ideal of $\widehat X_J$
in this ring. We first recall the indexing of a single basis
compatible with all these ideals.

\subsection{The common standard monomials}

Put $\mathcal P_\tau=\{J\mid J\leq\tau\}$.
On a maximal chain
$\tau=J_s>J_{s-1}>\cdots>J_0=L_m$
let $b_i$ be the bond of the cover $J_i>J_{i-1}$.
If $J_i=s_\beta J_{i-1}$ for a positive real root $\beta$, then
\[
 b_i=\langle J_{i-1}(\lambda),\beta^\vee\rangle ,
\]
where $J(\lambda)$ is the weight indexed by $J$
\cite[after Proposition~3.7]{CFL}.
For $r\geq0$ let $\mathrm{LS}_{\lambda,\tau}^+(r)$ consist of
the nonnegative rational vectors $\mathbf u$ on $\mathcal P_\tau$
supported on some such chain and satisfying, on that chain,
\begin{equation}\label{eq:affine-ls}
 \sum_{j=0}^s u_{J_j}=r,\qquad
 b_i\sum_{j=i}^s u_{J_j}\in\mathbb Z\quad(1\leq i\leq s).
\end{equation}
This is a union of sets, so a vector occurring on several chains
is counted once. These are the Lakshmibai--Seshadri indices of
\cite[Definitions~5.1--5.3]{CFL}. In particular the index set
does not depend on $k$.

Choose a basis of path vectors $p_{\mathbf u}$ in degree one as in
\cite[Definition~6.4 and Proposition~6.8]{CFL}. A product
$P=p_{\mathbf u^1}\cdots p_{\mathbf u^r}$ is standard if
\[
 \min\operatorname{supp}\mathbf u^i
       \ \geq\ \max\operatorname{supp}\mathbf u^{i+1}
                  \qquad(1\leq i<r).
\]
By \cite[Definition~7.1, Theorem~7.3 and Lemma~11.8]{CFL}, these
products are a basis of $(A_{\tau,k})_r$, indexed bijectively by
$\mathbf u=\mathbf u^1+\cdots+\mathbf u^r$ in
$\mathrm{LS}_{\lambda,\tau}^+(r)$. For $r>0$ put
\[
 \sigma(P)=\max\operatorname{supp}\mathbf u^1
          =\max\operatorname{supp}\mathbf u .
\]
The key compatibility statement on the \emph{affine cones} is
\begin{equation}\label{eq:affine-compatible}
 (I_J)_r=\operatorname{span}_k
     \{P\text{ standard of degree }r\mid \sigma(P)\nleq J\}
                  \qquad (J\leq\tau,\ r>0).
\end{equation}
Indeed, \cite[Definition~8.6 and Theorem~8.7(iv)--(vi)]{CFL} give
a basis on $\widehat X_J$ by restricting the products with
$\sigma(P)\leq J$, and all the other products vanish there.
The compatibility in \eqref{eq:affine-compatible} is stronger for
our purpose than reducedness of a projective intersection.

\begin{theorem}\label{thm:intersection}
In the notation of \eqref{eq:affine-three} and
\eqref{eq:affine-lower}, the original homogeneous quotient satisfies
\begin{equation}\label{eq:affine-intersection}
 A_{\rm win,k}\simeq A_{\tau,k}/(I_\kappa+I_\delta),\qquad
 I_\kappa+I_\delta=\bigcap_{J\in\mathcal L} I_J .
\end{equation}
In particular the original ideal is geometrically radical. Its
geometric components are the cones indexed by the maximal elements
of $\mathcal L$. The equalities hold over every field with the
forms of the cone ideals specified below. The ideal is prime,
equivalently geometrically prime, if and only if $\mathcal L$ has
a unique maximal element.
\end{theorem}

\begin{proof}
Over the algebraically closed field $k$, the images in $A_{\tau,k}$
of the linear forms in $F_-^\perp$ generate $I_\kappa$. In fact,
by Proposition~\ref{prop:cuts} the quotient by these forms is the
original one-sided quotient, identified with $k[\widehat X_\kappa]$
by Proposition~\ref{prop:affine-embedding}. The same reasoning
identifies the ideal generated by $F_+^\perp$ with $I_\delta$.
Since $(F_-\cap F_+)^\perp=F_-^\perp+F_+^\perp$ in the dual of
the finite exterior space, simultaneous restriction gives the
first isomorphism in \eqref{eq:affine-intersection}.

Fix a positive degree. All the spaces in
\eqref{eq:affine-compatible} are spanned by subsets of one basis.
A standard product is outside the sum on the left of the ideal
equality exactly when $\sigma(P)\leq\kappa$ and
$\sigma(P)\leq\delta$. In that case $J=\sigma(P)$ belongs to
$\mathcal L$ and $P$ is outside $I_J$. Conversely, if $P$ lies
outside any one $I_J$ for $J\in\mathcal L$, then $\sigma(P)\leq J$
implies both inequalities. Sums and intersections of these coordinate
subspaces are computed by unions and intersections of their basis
subsets. This proves the ideal equality in every positive degree.
All the ideals have zero degree-zero part, and $L_m\in\mathcal L$,
so it holds in degree zero as well.

Each $I_J$ is prime, since the Schubert cone is irreducible and
reduced. Its projectivization is nonempty, so $I_J$ does not
contain the irrelevant ideal. Thus the finite intersection is
radical and saturated with respect to the irrelevant ideal. In
particular the original equations leave no embedded component
at the cone vertex. By the equivalence of the shuffle equations
and stability on decomposable nonzero wedges over fields, this
reduced cone is precisely the cone of stable planes. Schubert
containment agrees with the order, so the maximal elements of
$\mathcal L$ index exactly its irreducible components.

For descent, let $k$ now be any field. For each $J\leq\tau$ use
the finite root product parametrizing $B[v_J]$ in
\cite[\S3.4]{CFL}, in any fixed order. In the large exterior
space the polynomial map
\[
 (z,y_1,\ldots,y_l)\longmapsto
 z\,x_{p_1,q_1}(y_1)\cdots x_{p_l,q_l}(y_l)e_J
\]
is defined over $k$ by \eqref{eq:affine-roots}. Here $l$ is the
number of root factors, and signs of the parameters can be absorbed
in the variables. After extension to an algebraic closure its image
is dense in $\widehat X_J$. Define the ideal over $k$ by the kernel
of the induced map from the ambient polynomial ring to
$k[z,y_1,\ldots,y_l]$. This kernel commutes with field extension
by flatness. For $J=\tau$ it agrees with the large-window ideal
by faithful flatness, giving $A_{\tau,k}=A_{\rm big,k}$.
For the other $J$ it induces the desired geometrically prime
$I_J$ in that quotient. The original equations commute with
field extension, as do finite intersections of subspaces.
Consequently \eqref{eq:affine-intersection} descends to $k$.
The distinct maximal members of $\mathcal L$ give incomparable
prime ideals already over $k$, since a containment would persist
over the algebraic closure. Their finite intersection is prime
exactly when there is just one of them.
\end{proof}

\subsection{Degree counts and integral relations}

\begin{corollary}\label{cor:affine-integral}
For any field $k$ and $r>0$ one has
\begin{equation}\label{eq:affine-count}
 \dim_k(A_{\rm win,k})_r=
 \#\{\mathbf u\in\mathrm{LS}_{\lambda,\tau}^+(r)\mid
                   \max\operatorname{supp}\mathbf u\in\mathcal L\}.
\end{equation}
The degree-zero dimension is one. Each integral homogeneous
quotient is finite free, and the relation lattice in each degree
is saturated. The same holds for the lattice of Pl\"ucker quadrics
after imposing the linear relations.
\end{corollary}

\begin{proof}
The count over an algebraically closed field follows from
\eqref{eq:affine-compatible} and \eqref{eq:affine-intersection}.
Extension of the ground field preserves dimensions. In particular,
the count uses only the combinatorial data in \eqref{eq:affine-ls}.
There is no need to choose the path vectors simultaneously over
all fields.

Write $B_r=(A_{\rm win,\mathbb Z})_r$. This is a finitely generated
abelian group, and the presentation by the original homogeneous
equations gives $B_r\otimes_{\mathbb Z} k=(A_{\rm win,k})_r$.
Its rational rank therefore equals the dimension modulo $p$ for
every prime $p$. In Smith normal form every cyclic torsion summand
would increase that dimension at a prime dividing its order.
Thus $B_r$ is free. The integral relation lattice is saturated
and is a direct summand in the ambient degree-$r$ lattice.
In particular the quotient and its finite free dual commute with
arbitrary base change. After imposing the linear relations, the
remaining quadratic relation lattice is
\[
 \ker\bigl(\operatorname{Sym}^2_{\mathbb Z} B_1
                          \longrightarrow B_2\bigr).
\]
It is generated by the projected Pl\"ucker quadrics by the original
presentation and is saturated since $B_2$ is free.
\end{proof}

The integral ring embeds degree by degree into its rational fiber.
It is therefore reduced, and it is a domain exactly when its rational
fiber is a domain. By Theorem~\ref{thm:intersection} this last
condition is equivalent to the existence of a unique maximal
common lower bound of $\kappa$ and $\delta$.

\subsection{A choice of integral linear forms}

There is a useful refinement of the rank formula. Here the integral input is the Demazure lattice of \cite{CFL}. The resulting linear forms depend on choices, and in general we make no assertion that they are single Pl\"ucker coordinates.

\begin{corollary}\label{cor:integral-paths}
In the situation of Theorem~\ref{thm:intersection}, one can choose integral linear combinations of the small-window Pl\"ucker coordinates indexed by the degree-one paths supported in $\mathcal L$. In every degree $r>0$, their standard products indexed by \eqref{eq:affine-count} form a basis of $(A_{\rm win,\mathbb Z})_r$, compatible with every base change.
\end{corollary}

\begin{proof}
Choose a reduced word for the maximal support element of each degree-one index $\mathbf u$ in the large interval. The associated divided-power weight vectors $v_{\mathbf u}$ form a basis of the integral Demazure lattice $D_{\tau,\mathbb Z}=U^+_{\mathbb Z}v_\tau$, a direct summand of the Weyl lattice. We use \cite[\S6, before (11), \S\S12.2--12.4, and statement (i) preceding Theorem~12.16 and its proof]{CFL}. Its specialization is the orbit span in every algebraically closed field. To see the latter assertion directly, the coefficients of each product of the root elements parametrizing the cell, applied to $v_\tau$, lie in this lattice. Indeed they are integral, they belong to its complex span by polynomial interpolation, and the lattice is a direct summand. Hence specialization contains the orbit span. Equality follows from the degree-one dimension count.

The dual basis consists after specialization of path vectors by \cite[Definition~6.4 and Lemma~6.5]{CFL}. They have the required weights and take Kronecker values on the chosen vectors. The integral wedge map carries $D_{\tau,\mathbb Z}$ into the finite large window, since this holds over $\mathbb C$ and the window is a coordinate summand. By Proposition~\ref{prop:affine-embedding} this map is injective over $\mathbb Q$ and modulo every prime, as can be checked over the algebraic closures. Smith normal form makes the integral inclusion split. Thus we may lift the dual basis to integral linear forms on that window.

For an explicit choice, let $M=m+a$ and take the $d^M$ degree-one prefix coordinates $q_i$ on the bottom $dM$ positions of the large window, with the signs from the change of wedge order. View them as coordinates on the large space. Put
\[
 H_{i,\mathbf u}=q_i(\iota_{\mathbb Z}v_{\mathbf u}),
 \qquad p_{\mathbf u}=\sum_i(H^{-1})_{\mathbf u,i}q_i .
\]
Indeed $H$ is an integral square matrix. In every algebraically closed field the $q_i$ restrict to a basis of the dual of the orbit span by Lemma~\ref{lem:bottom}, Theorem~\ref{thm:prefix} and Proposition~\ref{prop:affine-embedding}. Thus $\det H=\pm1$, and these $p_{\mathbf u}$ lift the desired dual basis.

Restrict these forms to the small window. In each algebraically closed field the indicated products are exactly the surviving standard basis by \eqref{eq:affine-compatible} and \eqref{eq:affine-intersection}. The map from the free abelian group on these indices to $B_r$ is between free groups of the same rank by Corollary~\ref{cor:affine-integral}. Its determinant is nonzero modulo every prime and is therefore a unit in $\mathbb Z$. Tensor the resulting isomorphism with the chosen base.
\end{proof}

\section{The component criterion}\label{sec:pair}

Write $D=dL+b_0$ with $0\le b_0<d$. The capacities are $L+1$ on the first $b_0$ chains and $L$ on the rest. The parameter $b_0$ is independent of the upper endpoint $b$ of the large window. We now finish the proof of Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The endpoint and single-chain cases treated in Section~\ref{sec:cuts} satisfy the pairing condition directly. In all other cases Theorem~\ref{thm:intersection} and Corollary~\ref{cor:affine-integral} prove geometric radicality and integral freeness. Every cone there has a nonzero extremal vector. Its homogeneous prime ideal therefore omits at least one coordinate and is saturated for $\mathfrak m$. The same holds for their intersection, and equality with the saturation descends by faithful field extension. In particular this step concerns $\mathfrak m$-torsion in the original quotient, independently of the assertion on abelian groups.

It remains to find when the finite set $\mathcal L$ in \eqref{eq:affine-lower} has a greatest element. Its diagrams are exactly the choices of the first $u_i$ places on chain $i$, where $0\le u_i\le\ell_i$ and $\sum_i u_i=m$. Write $v_i=\ell_i-u_i$, so $\sum_i v_i=n$. For a vector $w$ of nonnegative integers define
\[
 F_w(t)=\sum_i(w_i-t)_+=\max_{0\le j\le d}(W_j-jt),
\]
where $W_j$ is the sum of its $j$ largest entries. For fixed total $s$ and capacities $\ell$ in decreasing order one has $W_j\le\min(s,\sum_{i\le j}\ell_i)$. Greedy filling attains all these bounds, so maximizes $F_w$ simultaneously at every threshold. Conversely the values at the integer thresholds determine the multiset since $F_w(t-1)-F_w(t)=\#\{i:w_i\ge t\}$.

At the boundaries between groups of equal length the tail counts are
\begin{equation}\label{eq:pair-ends}
\begin{aligned}
 R_J(td)&=F_u(t),\\
 R_J(td+b_0)&=\sum_i (L-t-v_i)_+
                =d(L-t)-n+F_v(L-t)
                       \qquad(0\le t\le L).
\end{aligned}
\end{equation}
Indeed, after the longer group has been traversed there are $L-t$ positions left in every chain, and the holes are at the top. The two families of thresholds, with $F_w(L+1)=0$, show that a greatest diagram must realize both greedy multisets. This gives the required pairing.

Conversely, place a pairing in the appropriate length groups and arrange each group by nondecreasing $u_i$. Within each layer of each group the occupied positions now form a suffix. For a group of size $g$ with endpoint tail counts $E_0,E_g$, the count after $z$ steps is
\[
                       \min(E_0,E_g+g-z).
\]
This is an upper bound for every placement with these endpoints. Both endpoints are simultaneously maximal by \eqref{eq:pair-ends}, so every intermediate count is also maximal. This includes the last partial layer. Thus this diagram dominates every other one in Bruhat order. Theorem~\ref{thm:intersection} now gives the criterion. For a rectangle, the complements in $L$ of the greedy entries for $m$ give the greedy multiset for $n$, since there is at most one partially filled block.
\end{proof}

\begin{corollary}\label{cor:vacuum}
Under the assumptions of Theorem~\ref{thm:main}, in the window order put $p_{\mathrm{vac}}=p_{\{1,\ldots,m\}}$. Multiplication by $p_{\mathrm{vac}}$ is a split injection of abelian groups in each degree of the integral quotient. For every commutative ring $B$ one has
\[
 J_B:p_{\mathrm{vac}}^\infty=J_B:\mathfrak m^\infty=J_B .
\]
\end{corollary}
\begin{proof}
The assertion is immediate in the endpoint and single-chain cases. Otherwise, over an algebraically closed field, \eqref{eq:affine-intersection} embeds the quotient into the product of the coordinate rings of the lower cones. All contain $e_{L_m}$, since $L_m$ is the least diagram. The coordinate $p_{\mathrm{vac}}$, with the tail adjoined, takes value $\pm1$ there. It is thus nonzero in each domain, and multiplication is injective. This also holds over each prime field by extension of scalars. Between finite free abelian groups in successive degrees, injectivity over $\mathbb Q$ and modulo every prime forces each Smith invariant to be $1$. The splittings persist over $B$. Finally $\mathfrak m^j$ contains $p_{\mathrm{vac}}^j$ for every $j$.
\end{proof}

There is a numerical form of the test. If $A_i,B_i$ are the multiplicities of $i$ in $G_\ell(m),G_\ell(n)$, respectively, it is necessary and sufficient that
\begin{equation}\label{eq:pair-test}
     0\le\sum_{j=0}^i(A_j-B_{L+1-j})\le A_i
                                   \qquad(0\le i\le L+1).
\end{equation}
Indeed, the numbers $x_i,y_i$ of long and short chains occupied to level $i$ must satisfy $x_i+y_i=A_i$, $x_i+y_{i-1}=B_{L+1-i}$, with $y_{-1}=0$. The sum in \eqref{eq:pair-test} is $y_i$. Its final value is zero, and the total capacity fixes the number of long chains. Thus nonnegativity of both counts suffices.

\begin{example}
For $(2,1,1)$ and $m=2$, both multisets require the only block of length two, so the cone is reducible. This is the two-plane example in \cite[Example~1]{HNSS}. For $(3,3,2)$ and $m=4$, both multisets are $(3,1,0)$. The sums $3+0,0+3,1+1$ give a pairing, hence the original ideal is geometrically prime.
\end{example}

\appendix
\section{Two divisibility conditions on monic factors}\label{app:roots}

The two complementary factors of each chain give two ways to straighten
a product of Schur classes. We construct a common decreasing order for
these operations. Under a length hypothesis the surviving products form
a basis, even when the two divisibility conditions involve common roots.

\subsection{Eliminating a longest chain}

For a finite ordered family take $a_i,b_i\ge 0$ and
$\ell_i=a_i+b_i>0$. Let $P_i,Q_i$ be monic of degrees $a_i,b_i$,
write $P=\prod_i P_i$, $Q=\prod_i Q_i$, and put
$r=\sum_i a_i$, $s=\sum_i b_i$. For $k,h\ge 0$ set
\begin{equation}\label{eq:roots-ring}
 R(k,h)=\mathbb Z[\{P_i,Q_i\}_i]\big/
 \bigl(P_iQ_i=X^{\ell_i}\ (\text{all }i),
          \ X^k\mid P,\ X^h\mid Q\bigr).
\end{equation}
The variables are the nonleading coefficients. Polynomial identities
and divisibilities impose all coefficients of differences and of monic
division remainders, respectively. The coefficient $j$ places below the
leading term has degree $j$.

To obtain this presentation for $R_{\ell,a}$, discard each empty or
full chain. Its factors are forced, and powers of $X$ cancel over every
coefficient ring. Recompute $m=\sum a_i$ and $n=\sum b_i$ on the
active chains. If none remain, the ring is $\mathbb Z$. Otherwise
choose a longest chain $0$ of length $L_0$ and use $P,Q,r,s$ for the
remaining family. Then
\begin{equation}\label{eq:roots-eliminate}
 R_{\ell,a}\simeq R(k,h),\qquad
 k=(m-L_0)_+=(r-b_0)_+,\qquad
 h=(n-L_0)_+=(s-a_0)_+,
\end{equation}
where $v_+=\max(v,0)$. Indeed, write $G^\sharp(z)=z^{\deg G}G(1/z)$
for a monic polynomial $G$. Since $P^\sharp Q^\sharp=1$, the equations
$P_0^\sharp P^\sharp=1$ and $P_0^\sharp Q_0^\sharp=1$ force
$P_0^\sharp=Q^\sharp$ and $Q_0^\sharp=P^\sharp$.
Conversely these substitutions work exactly when
$\deg Q^\sharp\le a_0$ and $\deg P^\sharp\le b_0$, which give
\eqref{eq:roots-eliminate}. The isomorphism preserves degrees.
Products on the remaining chains lift with class $1$ on chain $0$.

\subsection{A common order for the two reductions}

Choose $J_i=\{u_{i,1}<\cdots<u_{i,a_i}\}\subseteq
\{0,\ldots,\ell_i-1\}$. Write
\[
 \lambda^{(i)}_{a_i+1-j}=u_{i,j}-j+1,\qquad
 s_J=\prod_i s_{\lambda^{(i)}}(P_i),\qquad
 w(J)=\sum_i\left(\sum_{x\in J_i}x-\binom{a_i}{2}\right),
\]
where $s_\lambda(P_i)$ is evaluated in the formal roots of $P_i$.
The reflected holes
$J_i^\vee=\{\ell_i-1-x:0\le x<\ell_i,\ x\notin J_i\}$
encode the transposed partition. Indeed $u_{i,j}-j+1$ counts the
holes before particle $j$, and the reflected count for a hole is the
number of particles after it.

Read the sets $J_i$ in the given chain order, each in increasing
order. Start a counter at $0$ and increase it by one on reading $x$
if $x$ is at most its current value. Run a second counter on
$J_i^\vee$, again in increasing order within each chain and in the
\emph{same} chain order. Denote by $S(k,h)$ the tuples for which the
two final values are at least $k$ and $h$, respectively.

\begin{theorem}\label{thm:span}
For every family, every common order and all $k,h\ge 0$, the classes
$s_J$ with $J\in S(k,h)$ span $R(k,h)$ over $\mathbb Z$ in each
degree.
\end{theorem}

\begin{proof}
Order the vectors $(|\lambda^{(i)}|)_i$ lexicographically in reading
order. The separate factor rings have the rectangular Schur bases.
We show that failure of either test expresses a product in terms of
products with strictly smaller vectors and the same total degree.
A zero threshold needs no test. If $k>r$ or $h>s$, one remainder
contains the coefficient $1$ and the successful set is empty.

Suppose the first test fails, with $1\le k\le r$. Concatenate the
positions to give $u_1,\ldots,u_r$ and put $c=r-k+1$. There are at
least $c$ failures to advance. At the $j$th such failure, in place
$d_j$, the counter is $d_j-j$, so $u_{d_j}\ge d_j-j+1$.
Take the first $c$ failures. Within a chain all places after a failure
also fail. Thus only the last chain used might have a selected segment
short of its right endpoint. Slide that segment to the endpoint.
A shift by $v$ increases each position value by at least $v$, so the
resulting places still satisfy
\[
 d_1<\cdots<d_c,\qquad u_{d_j}\ge d_j-j+1,
 \qquad\text{the selected places in each chain form a suffix.}
\]

Let $y_1,\ldots,y_r$ be the successive root variables, grouped by
chain. Set $h_0=1$ and $h_j=0$ for $j<0$ for the complete symmetric
functions. Consider
\[
 F=\det\bigl(h_{d_i-j+1}(y_{d_i},\ldots,y_r)\bigr)_{i,j=1}^c,
 \qquad I=(e_c(y),\ldots,e_r(y)).
\]
We have $F\in I$ over $\mathbb Z$. Replace the first column by the
sum of the columns with multipliers $(-1)^{j-1}e_{j-1}(y)$.
The first multiplier is $1$, and modulo $I$ the new entry in row $i$
is $[z^{d_i}]\prod_{v<d_i}(1-zy_v)=0$.

The component of $F$ of lexicographically highest vector of group
degrees is the single monomial
\begin{equation}\label{eq:roots-suffix}
 M=\prod_{i=1}^c y_{d_i}^{d_i-i+1}.
\end{equation}
Indeed, at a group endpoint $v$ put $A=\#\{i:d_i\le v\}$. The
degree in $y_1,\ldots,y_v$ of a monomial from permutation $\sigma$
is at most
\[
 \sum_{i\le A}(d_i-\sigma(i)+1)
 \ \le\ \sum_{i\le A}(d_i-i+1).
\]
Equality at every endpoint forces $\sigma$ to preserve each such
prefix of rows and forces these rows to use only variables in the
corresponding prefix. The component attaining all the bounds therefore
factors into determinants on the selected suffixes. On a suffix of
size $b$, the integer $t=d_i-i+1$ is constant. Writing its variables
as $x_1,\ldots,x_b$, the factor is
\[
 \det\bigl(h_{t+p-j}(x_p,\ldots,x_b)\bigr)_{p,j=1}^b
       =\prod_{p=1}^b x_p^t .
\]
For $j=1,\ldots,b-1$ in that order subtract $x_b$ times column $j+1$
from column $j$. The last row now ends in $x_b^t$ with all other
entries zero, and the remaining minor omits $x_b$. Induction gives
the formula and proves \eqref{eq:roots-suffix} with coefficient $1$.

Multiply $F$ by $y^u/M$ and in each group of size $a$ apply
\[
 f\longmapsto
 \frac{\operatorname{Alt}(f)}
      {\operatorname{Alt}(y_1^0y_2^1\cdots y_a^{a-1})},
\]
using local indices. This is integral by Vandermonde divisibility
and linear over the groupwise symmetric ring. The result is therefore
in the ideal generated there by $e_c,\ldots,e_r$, which vanishes by
$X^k\mid P$. The leading monomial gives $s_J$. A repeated exponent
within a group gives zero. Otherwise sorting gives a signed Schur
product, and any partition exceeding its width gives zero by the
first row of Jacobi--Trudi in the factor ring. Each group degree
has decreased by the fixed amount $\binom a2$, so all surviving
lower terms have strictly smaller area vectors.

For the second test interchange $P_i$ and $Q_i$. The factor identity
gives $e_j(Q_i)=(-1)^j h_j(P_i)$ in root notation. Dual Jacobi--Trudi
then gives $s_{\lambda'}(Q_i)=(-1)^{|\lambda|}s_\lambda(P_i)$.
Transposition preserves each area, so the second reduction decreases
the same vector. There are only finitely many labels, proving
termination and the assertion.
\end{proof}

\begin{remark}
The polynomial $F$ is the reverse-skip Demazure character in reversed
variables from \cite[Lemma~3.4, (3.4)--(3.5)]{HRS}.
For the one-sided use of these characters see
\cite[(3.12), Theorem~3.6, Lemma~3.7 and Proposition~3.11]{Rhoades}.
To see the identification, reverse rows, columns and variables, putting
$x_j=y_{r+1-j}$, $f_p=r+1-d_{c+1-p}$ and
$\mu_p=d_{c+1-p}-c+p$. One obtains
$\det h_{\mu_p-p+j}(x_1,\ldots,x_{f_p})$.
For the flag $f_p=p$ this is $\prod_p x_p^{\mu_p}$, by subtracting
$x_1$ times the preceding column from each column after the first,
from right to left, and inducting. Otherwise decrease the first
$f_p>p$ to $j=f_p-1$. The operator
$\pi_j g=(x_jg-x_{j+1}\tau_j g)/(x_j-x_{j+1})$, with $\tau_j$
interchanging these two variables, restores the original determinant.
Indeed, the other rows are symmetric in the pair, and $\pi_j$ extends
$h_v(x_1,\ldots,x_j)$ by one variable. This is the key recursion
moving weight $\mu_p$ to the empty position $j+1$. This gives
the reversal of the weak composition with entries $d_i-i+1$ in
positions $d_i$ and zeros elsewhere.
The additional point in \eqref{eq:roots-suffix} is uniqueness of the
leading term even after grouping by chain degrees. This permits the
same order on both sides after alternation.
\end{remark}

\subsection{A family with overlapping sets of roots}

Suppose the family in \eqref{eq:roots-ring} is nonempty. Read a
shortest chain $*$ last, and write
\begin{equation}\label{eq:roots-length}
 L=\ell_*,\qquad U=\max\{L,k,h,k+h-L\},\qquad
 \ell_i\ge U\quad(i\ne *).
\end{equation}
The last inequalities are our length hypothesis. They hold, in
particular, when every length is at least $\max(k,h)$.
Take an ordered pool $\{1,\ldots,U\}$ of labels, with $K$ its first
$k$ and $H$ its last $h$ labels. For $i\ne *$ take $C_i$ to consist
of the pool and $\ell_i-U$ private labels, all private labels distinct.
Put
\[
 \delta=(k-L)_+,\qquad C_*=\{\delta+1,\ldots,\delta+L\}.
\]
Since $U=L+(k-L)_++(h-L)_+$, the intersection $K\cap H$ lies in
$C_*$. Within $C_*$ the intersections with $K,H$ are its first
$\min(k,L)$ and last $\min(h,L)$ labels, respectively.

Give every label, including every pool label, an independent variable
$z_\alpha$. Put $B=\mathbb Z[z_\alpha]$ and
$F_C(X)=\prod_{\alpha\in C}(X-z_\alpha)$. Let $A_B$ be the
$B$-algebra of the same monic factors defined by
\begin{equation}\label{eq:roots-family}
 P_i Q_i=F_{C_i}\quad(\text{all }i),\qquad
 F_K\mid P,\qquad F_H\mid Q .
\end{equation}

\begin{theorem}\label{thm:roots}
Under \eqref{eq:roots-length}, the products $s_J$, $J\in S(k,h)$,
form a $B$-basis of $A_B$. In particular this algebra is finite and flat
over $B$, with the same basis after arbitrary base change, including
collisions of roots. At $z_\alpha=0$ these products give a graded
integral basis of $R(k,h)$, with Hilbert series
\[
 \operatorname{Hilb}_{R(k,h)}(q)=\sum_{J\in S(k,h)}q^{w(J)} .
\]
\end{theorem}

\subsection{Counting both tests simultaneously}

A choice of subsets $D_i\subseteq C_i$, $|D_i|=a_i$, is admissible if
\begin{equation}\label{eq:roots-cover}
 K\subseteq\bigcup_iD_i,\qquad
 H\subseteq\bigcup_i(C_i\setminus D_i).
\end{equation}
We prove that the number of admissible choices is $|S(k,h)|$.
Encode the particle positions of a chain of length $\ell$ by the
ones in a binary word of weight $a$. Given initial counters $(s,t)$,
let $(c,d)$ denote their values after this word. Write
$T_{\ell,a}g(s,t)$ for the sum of $g(c,d)$ over all such words.
In this count $s$ denotes a counter. Put
\[
 E_0(s)=1,\qquad E_p(s)=(-1)^s\binom{p-1}{s}\quad(p\ge 1),
\]
with out-of-range lower indices giving zero.

\begin{lemma}\label{lem:roots-transfer}
For $p,q\ge 0$ with $p+q\le\ell$,
\[
 T_{\ell,a}(E_p\otimes E_q)
     =\binom{\ell-p-q}{a-q}\,E_p\otimes E_q .
\]
\end{lemma}

\begin{proof}
First suppose $p,q>0$. We may assume $s<p$ and $t<q$, since
the counters never decrease. Only $c<p,d<q$ contribute, so
$c+d\le\ell-2$. For $c<\ell$ the first counter ends at $c$
precisely when the first $c$ places contain $c-s$ ones and the
next place contains a zero. Indeed the $j$th of these ones is at
position at most $s+j-1$ and is accepted. Conversely, every accepted
one lies before position $c$. A rejected one before $c$ would freeze
the counter below $c$, and a one at $c$ would advance it again.
The other counter has the reflected
description with zeros and ones exchanged. The two segments including
their stopping places are disjoint. The word count is therefore
\[
 \binom cs\binom dt
 \binom{\ell-c-d-2}{a-(c-s)-t-1}.
\]
Multiply by $E_p(c)E_q(d)$ and sum. Using
$\binom{p-1}c\binom cs=\binom{p-1}s\binom{p-1-s}{c-s}$
and its analogue for $d$, the factor left after removing
$E_p(s)E_q(t)$ is
\begin{align*}
 &[X^{a-t-1}](1+X)^{\ell-s-t-2}
 \left(1-\frac{X}{1+X}\right)^{p-1-s}
 \left(1-\frac{1}{1+X}\right)^{q-1-t}\\
 &\hspace{20mm}=[X^{a-t-1}]X^{q-1-t}(1+X)^{\ell-p-q}
 =\binom{\ell-p-q}{a-q}.
\end{align*}
For $p>0,q=0$ the one-sided count is
$\binom cs\binom{\ell-c-1}{a-(c-s)}$.
The same sum for $s<p$ gives the factor
\[
 [X^a](1+X)^{\ell-s-1}
 \left(1-\frac X{1+X}\right)^{p-1-s}
 =\binom{\ell-p}a .
\]
Reflection and exchange of the two symbols give the case $p=0,q>0$.
For $p=q=0$ count all words.
\end{proof}

Fix the last word, using the natural order on $C_*$ to identify its
ones with $D_*$. The numbers of requirements still unmet are
\begin{align*}
 Z&=|K\setminus D_*|
   =k-\#\{\text{ones in the first }\min(k,L)\text{ places}\},\\
 O&=|H\setminus(C_*\setminus D_*)|
   =h-\#\{\text{zeros in the last }\min(h,L)\text{ places}\}.
\end{align*}
An absent label contributes to neither covering set. The two unmet
sets are disjoint because $K\cap H\subseteq C_*$, so $Z+O\le U$.

The last word succeeds from $(s,t)$ precisely if $s\ge Z,t\ge O$.
Indeed for $s<k$ the first $k-s$ ones must all be accepted. Their
positions minus their zero-based indices are nondecreasing, so it
suffices that the $(k-s)$th one exist and have position less than $k$.
The second assertion follows by reflection. Now
\[
 \mathbf 1_{s\ge Z}=\sum_{p=0}^Z(-1)^p\binom Zp E_p(s).
\]
For $s\ge Z$ only $p=0$ contributes. For $s<Z$ the sum vanishes by
the $Z$th finite difference of the polynomial
$(-1)^s\binom{p-1}s$ in $p$, whose value at zero is $1$.

Multiply the two threshold expansions and apply the transfer operators
of all preceding chains, evaluated at $(0,0)$. Every term has
$p+q\le Z+O\le U$, so Lemma~\ref{lem:roots-transfer} applies at
every step. As $E_p(0)=1$, the number of successful prefixes is
\begin{equation}\label{eq:roots-count}
 \sum_{p=0}^Z\sum_{q=0}^O(-1)^{p+q}\binom Zp\binom Oq
           \prod_{i\ne *}\binom{\ell_i-p-q}{a_i-q}.
\end{equation}
This is also inclusion--exclusion for \eqref{eq:roots-cover} with
$D_*$ fixed. Violating $p$ specified requirements of the first kind
and $q$ of the second forces every preceding $D_i$ to avoid the first
$p$ labels and contain the other $q$. They are disjoint and all occur
in every preceding chain. Summing over last words gives the claimed
equality, also when the prefix is empty.

\subsection{Freeness of the equations}

\begin{proof}[Proof of Theorem~\ref{thm:roots}]
Filter $A_B$ by coefficient degree, placing $B$ in degree zero.
The highest parts of the factor equations give $P_iQ_i=X^{\ell_i}$.
For $j<k$ the coefficient of $X^j$ in the remainder of $P$ by $F_K$
is $[X^j]P$ plus a $B$-linear combination of $[X^u]P$ for $u\ge k$.
The latter have strictly smaller weights $r-u$ than $r-j$.
The same argument applies to $Q$. If either requested divisor has
larger degree than its dividend, both algebras are zero. Otherwise
we obtain a surjection
\[
 R(k,h)\otimes_{\mathbb Z}B\longrightarrow\operatorname{gr} A_B .
\]
Theorem~\ref{thm:span} and induction on filtration degree now give
a surjection $B^{S(k,h)}\to A_B$ by the indicated Schur products.

Over $\operatorname{Frac}(B)$ the distinct labels give distinct roots.
Each admissible choice gives a point by setting $P_i=F_{D_i}$ and
$Q_i=F_{C_i\setminus D_i}$. Different choices differ in some
coefficient, so evaluation surjects onto the product of the fields
at these points by finite interpolation. By \eqref{eq:roots-count}
summed over last words there are $|S(k,h)|$ points. The surjection
from the free module is therefore an isomorphism over the fraction
field. Its kernel over $B$ is a submodule of a free module over a
domain and hence is zero. This proves freeness for the equations
\eqref{eq:roots-family} themselves. Tensoring the resulting basis
isomorphism proves the assertions on base change. The zero-root
specialization is graded with $\deg s_J=w(J)$.
\end{proof}

\begin{example}\label{ex:roots-twelve}
Take four chains of length two with one particle each, $k=3$ and
$h=2$. These data arise by eliminating a chain of length three with
two particles. Each singleton equals its reflected hole set. Both
tests succeed exactly when at least one of the first two chains has
its particle at position zero, giving $12$ labels in any common order.
Writing $P_i=X-x_i$ gives
\[
 R(3,2)=\mathbb Z[x_1,\ldots,x_4]/(x_i^2\ (1\le i\le4),e_2,e_3,e_4).
\]
In degree two the sole relation among squarefree monomials is the
primitive sum $e_2$. Modulo the squares the cubic omitting $x_i$ is
$e_3-x_i e_2$. Thus the Hilbert series is $1+4q+5q^2$, and the
integral rank is $10$. This shows that simultaneous success alone
does not imply independence. The example is torsion-free, and
\eqref{eq:roots-length} is only a sufficient condition.
\end{example}

\section{Integral bases at widths at most three}\label{app:three}

We use the notation of \eqref{eq:roots-ring}. A chain is \emph{active}
if \(a_i,b_i>0\), where \(\ell_i=a_i+b_i\). When restricting to a
subfamily we specify the widths directly, without recomputing them
from the chain lengths.

\subsection{A group of factors in the common pool}

The following reduction works in arbitrary widths. Partition the
chains into two families \(\mathcal S,\mathcal L\), with
\(\mathcal L\ne\varnothing\). Write \(P_{\mathcal S}=\prod_{i\in\mathcal S}P_i\)
and use analogous notation for the other products. Suppose
\[
 \begin{gathered}
 a=\sum_{i\in\mathcal S}a_i,\qquad b=\sum_{i\in\mathcal S}b_i,\\
 e=a+b\le\min(k,h),\qquad
 L=\min_{i\in\mathcal L}\ell_i\ge\max(k,h).
 \end{gathered}
\]
For \(i\in\mathcal S\) take pairwise disjoint label sets \(C_i\)
of sizes \(\ell_i\), and put \(C=\bigcup_{i\in\mathcal S}C_i\).
Adjoin an ordered set \(D\) of \(L-e\) new labels. For each
\(i\in\mathcal L\), let \(C_i\) consist of \(C\cup D\) and
\(\ell_i-L\) private labels, all distinct and outside the pool.
Let \(D_-\) be the first \(k-e\) labels of \(D\), and \(D_+\) the
last \(h-e\). In \eqref{eq:roots-family} use these \(C_i\) and
\[
 K=C\cup D_-,\qquad H=C\cup D_+.
\]
As before \(B=\mathbb Z[z_\alpha]\) has an independent variable for
every label. Write \(\mathcal A\) for the \(B\)-algebra given by
\(P_iQ_i=F_{C_i}\) for \(i\in\mathcal S\) alone.

\begin{proposition}\label{prop:pool}
Read a shortest chain of \(\mathcal L\) last in that family.
The resulting algebra of \eqref{eq:roots-family} is free over
\(\mathcal A\) on the Schur products of \(\mathcal L\) indexed by
\(S_{\mathcal L}(k-a,h-b)\). Over \(B\) a basis is obtained by
multiplying these by all rectangular Schur products of \(\mathcal S\).
The two basis maps persist under arbitrary base change over
$\mathcal A$ and over $B$, respectively. In particular, at zero roots,
\begin{equation}\label{eq:three-pool}
 H_{R(k,h)}(q)=H_{R_{\mathcal S}(0,0)}(q)\,
                     H_{R_{\mathcal L}(k-a,h-b)}(q).
\end{equation}
\end{proposition}

\begin{proof}
We have \(P_{\mathcal S}Q_{\mathcal S}=F_C\).
Cancelling monic factors gives the equivalent divisibilities
\[
 Q_{\mathcal S}F_{D_-}\mid P_{\mathcal L},\qquad
 P_{\mathcal S}F_{D_+}\mid Q_{\mathcal L}.
\]
Cancellation works over every \(\mathcal A\)-algebra. In particular,
applying it in the two universal quotients shows equality of the
remainder ideals.

Take a faithfully flat finite free extension of \(\mathcal A\) in
which \(P_{\mathcal S}\) and \(Q_{\mathcal S}\) split. One constructs it
by adjoining a root of a monic polynomial of positive degree, dividing
out the corresponding linear factor and repeating. Each step is free
of positive rank. Let \(u_1,\ldots,u_b\) and \(v_1,\ldots,v_a\) be the
roots of \(Q_{\mathcal S}\) and \(P_{\mathcal S}\), respectively,
counted with multiplicity. Over this extension specialize the ordered
pool of Theorem~\ref{thm:roots} for \(\mathcal L\) to the list
\[
 \bigl(u_1,\ldots,u_b,\ (z_\alpha)_{\alpha\in D},\
       v_1,\ldots,v_a\bigr).
\]
Its polynomial is \(F_CF_D\). The first \(k-a=b+k-e\) entries
give \(Q_{\mathcal S}F_{D_-}\), and the last \(h-b=a+h-e\)
give \(P_{\mathcal S}F_{D_+}\). The private roots stay unchanged.
Both reduced widths are at most \(L\), so the theorem applies with
\(U=L\), including any overlap inside \(D\). The map from the free
\(\mathcal A\)-module on the stated products to the algebra is thus
an isomorphism after faithfully flat extension, hence already over
\(\mathcal A\). Each separate factor of \(\mathcal A\) has its full
rectangular Schur basis by Theorem~\ref{thm:roots} with zero widths.
Tensoring these bases and then specializing proves the claims.
\end{proof}

\subsection{The width bound}

\begin{theorem}\label{thm:three}
For every finite family of active chains and all \(0\le k,h\le3\),
the graded abelian group \(R(k,h)\) has a homogeneous basis consisting
of images of Schur products \(s_J\). The same representatives give a
basis after extension of scalars to any commutative ring.
\end{theorem}

We give the basis construction and, for \(k=h=3\), a formula that
separates out all chains of length two. Call these chains \emph{short},
write \(T\) for their index set and \(t=|T|\), and denote the remaining
family by \(\mathcal L\). A configuration \(x=(J_i)_i\) specifies the
occupied positions in each chain, numbered from \(0\) to
\(t_i=\ell_i-1\). We use the two sets
\[
 \Gamma(x)=\{i:0\in J_i\},\qquad
 \Delta(x)=\{i:t_i\notin J_i\}.
\]
Write \(A(q)\) for the enumerator of all configurations of \(\mathcal L\)
by Schur degree, and \(M(q)\) for the enumerator with both \(\Gamma\)
and \(\Delta\) nonempty on \(\mathcal L\). Put
\(B(q)=H_{R_{\mathcal L}(2,2)}(q)\).
For \(\mathcal L=\varnothing\) these polynomials are \(1,0,0\),
respectively. The formulas to be proved are
\begin{equation}\label{eq:three-one}
 H_{R(3,3)}(q)=(1+q)B(q)\qquad(t=1)
\end{equation}
and, for \(t\ge2\),
\begin{equation}\label{eq:three-many}
 \begin{aligned}
 H_{R(3,3)}(q)
   ={}&q^t B(q)+(tq^{t-1}+q^{t-2})M(q)\\
     &+\big((1+q)^t-q^t-tq^{t-1}-q^{t-2}\big)A(q).
 \end{aligned}
\end{equation}
For \(t=0\) the basis of Theorem~\ref{thm:roots} applies to every
nonempty family. The decompositions behind these formulas are additive.

\subsection{The coefficient relations}

Identify each Schur product with its configuration in the tensor
product of the increasing exterior bases. Denote by \(E^{(i)}_{uv}\)
the action of a matrix unit as a derivation on the \(i\)-th exterior
power. It replaces \(v\) by \(u\) with the sign of reordering, giving
zero if the replacement is impossible. Set
\[
 \begin{gathered}
 D_i=E^{(i)}_{01},\qquad H_i=E^{(i)}_{t_i-1,t_i},\qquad
 D=\sum_i D_i,\qquad H=\sum_i H_i,\\
 W=-\sum_{i\notin T} E^{(i)}_{02}+\sum_{i<j}D_iD_j,\qquad
 Y=\sum_{i\notin T} E^{(i)}_{t_i-2,t_i}+\sum_{i<j}H_iH_j.
 \end{gathered}
\]
In particular \(D_i=H_i\) on a short chain. We describe the relations
as rows with one column for each Schur product.

\begin{lemma}\label{lem:three-rows}
Let \(k=3\) and \(0\le h\le3\). Delete the coordinates satisfying
any of the following conditions, and denote the resulting projection
by \(\pi\).
\[
 \begin{array}{ll}
 \Gamma=\varnothing,&\Gamma=\{i\}\quad(i\in T),\\
 \Delta=\varnothing\quad(h\ge1),&
 \Delta=\{i\}\quad(i\in T,\ h=3).
 \end{array}
\]
On the remaining coordinates a full set of additive relations is
\[
 \begin{array}{ll}
 \pi Dv,\ \pi Wv &\bigl(\Gamma(v)=\varnothing\bigr),\\
 \pi Hw\quad(h\ge2),\quad \pi Yw\quad(h=3)
                      &\bigl(\Delta(w)=\varnothing\bigr).
 \end{array}
\]
All operators act on the original configurations before projection.
\end{lemma}

\begin{proof}
The ideal of the vertical divisibility conditions in the tensor
product of the rectangle rings is the sum of the images of
multiplication by \([X^j]\prod_iP_i(X)\) for \(0\le j<k\).
Let \(S_i\) raise each basis vector by one position and kill the top
vector. Up to a sign in each coefficient, the multiplication matrices
are the coefficients of
\(\bigotimes_i\bigwedge^{a_i}(S_i+yI)\).
Indeed, in the alternant description, multiplication by
\(\prod_x(x+y)\) over all particle variables raises each exponent by
one or contributes \(y\). Repeated exponents vanish, as do terms
outside the rectangle.

Right multiply by
\(\bigotimes_i\bigwedge^{a_i}((I+yS_i^{\mathrm t})^{-1})\).
Both this polynomial matrix and its inverse have constant term \(I\).
Coefficient convolution in the two directions thus preserves the sum
of the first \(k\) coefficient images. For a single chain, writing
\(e_{uv}\) for the matrix unit before taking exterior powers, we have
\begin{equation}\label{eq:three-operator}
 (S+yI)(I+yS^{\mathrm t})^{-1}
  =S+\sum_{u=0}^{\ell-1}(-1)^u y^{u+1}e_{0u},
\end{equation}
since \(I-SS^{\mathrm t}=e_{00}\). At most one particle per chain
can use the second summand. For a source with no occupied top, the
ordinary shift gives a configuration \(v\) with \(\Gamma(v)=\varnothing\),
and every such \(v\) occurs exactly once. The first three coefficients
on this source are \(v,Dv,Wv\). An occupied top in the source must
return to position zero at cost \(\ell_i\) in the exponent of \(y\).
Through order two this is possible only for a single short chain,
with ordinary shifts elsewhere. These sources give, up to sign, all
individual coordinates with \(\Gamma=\{i\}\), \(i\in T\).

For the horizontal coefficients use the reflected holes
\(J_i^\vee=\{t_i-u:0\le u\le t_i,\ u\notin J_i\}\).
This transposes each partition.
The identity \(P_iQ_i=X^{\ell_i}\) exchanges elementary and complete
symmetric functions up to degree signs, so the same calculation
applies in this basis. An adjacent move of a hole is the particle
move \(H_i\). In a two-step move the intermediate position is occupied
on exactly one of the two sides. The reordering signs are therefore
opposite, giving the positive local term in \(Y\). This also exchanges
\(\Gamma\) and \(\Delta\), yielding precisely the stated deletions.
All relations are homogeneous, since each coefficient of order \(j\)
lowers the degree by \(j\) relative to the ordinary shift.
\end{proof}

\subsection{Elimination and the basis}

We use two integral operations. If a column has a unit entry in just
one row and is zero in every other row, solve for that coordinate
and delete the row and column. The other relations are unchanged.
For a matrix consisting only of projected \(D,H\) rows, negate the
\(H\) rows. Each column then has at most one \(+1\) and at most one
\(-1\). Indeed a \(D\) term has a unique occupied bottom, which
determines the inverse move, and an \(H\) term has a unique missing
top with the same property.

In each degree take the rows as vertices, add one auxiliary vertex,
and regard the columns as oriented edges, attaching any missing end
to the auxiliary vertex. A zero column is a loop there. The matrix
is the incidence matrix with the auxiliary row omitted. Take a
spanning forest, rooting the component of the auxiliary vertex there.
Successive leaf relations solve for the tree edges with unit
coefficients. In every other component the last row is redundant
because the sum of the rows is zero. Thus the original coordinates
off the forest form a basis of the quotient. With \(e\) edges,
\(v\) vertices including the auxiliary vertex and \(c\) components,
the rank in that degree is \(e-v+c\).

\begin{proof}[Proof of Theorem~\ref{thm:three} and the Hilbert formulas]
The empty family gives \(\mathbb Z\) when \(k=h=0\) and zero otherwise.
For a nonempty family we can assume \(k\ge h\) by reflected holes.
If \(k\le2\) or \(t=0\), every length is at least \(k\), so
Theorem~\ref{thm:roots} applies. For \(k=3,\ h\le2,\ t=1\), read the
short chain last. The length bound of that theorem is
\(\max(2,3,h,3+h-2)=3\) on all other chains. This leaves only the
following cases.

\paragraph{At least two short chains.}
Fix distinct \(s,u\in T\). If \(h\le2\), the column \(D_sD_u v\)
survives in every row \(\pi Wv\) with coefficient \(+1\).
It has exactly two occupied bottoms and at least two missing tops,
so neither first-order family can meet it. Reversing the two short
moves recovers \(v\) uniquely. Delete these rows and their indicated
columns, then apply the forest construction.

Suppose now that \(h=3\). The same column works for
\(\Gamma(v)=\varnothing,\ \Delta(v)\ne\varnothing\), since it now
has at least three missing tops and cannot occur in a \(Y\) row.
Symmetrically, for \(\Delta(w)=\varnothing,\ \Gamma(w)\ne\varnothing\)
use \(H_sH_u w\), which has at least three occupied bottoms.
These two sets of columns are disjoint. Delete both sets and their
corresponding rows.

It remains to treat the rows of order two on configurations \(z\)
with \(\Gamma(z)=\Delta(z)=\varnothing\). Write \(D',H'\) for the
sums over \(\mathcal L\) alone, and put
\[
 C=\sum_{\substack{i<j\\ i,j\in T}}D_iD_j,\qquad
 K=[H',D']=-\sum_{\ell_i=3}E^{(i)}_{02}.
\]
The commutator follows from \([e_{12},e_{01}]=-e_{02}\) on a chain of
length three. The moves commute on longer chains and across factors.
We claim
\[
 \pi Wz=\pi(C+K)z,\qquad \pi Yz=\pi(C-K)z,\qquad
 \pi Kz=\pi(HD'z-DH'z).
\]
In \(Wz\) a move on a short chain paired with one on a longer chain
leaves just one missing top, on a short chain. A pair on longer chains
or a jump on a chain of length at least four leaves no missing top.
All these terms are deleted. The reflected argument gives the second
identity. In the third, the extra terms from
\(\sum_{i\in T}D_i(D'-H')z\) are deleted for the same reasons or their
reflections. Every term of \(D'z\) still has all tops occupied, and
every term of \(H'z\) still has all bottoms empty. Thus the final
expression is an integral combination of the first-order rows.
Both second-order rows reduce to the same \(Cz\), without division
by two. Retain just one copy and use \(D_sD_u z\) as its unit column.
The two occupied bottoms and two missing tops determine the pair,
and reversing the moves determines \(z\).

Group the surviving coordinates by the subset of short chains whose
particle lies at the bottom. If this subset is empty, the remaining
relations are exactly the first-order relations on \(\mathcal L\)
after deletion of \(\Gamma=\varnothing\) or \(\Delta=\varnothing\)
there. Indeed, a short move in a first-order row was already deleted.
This gives \(R_{\mathcal L}(2,2)\) with a degree shift of \(t\).
For a singleton subset, both \(\Gamma\) and \(\Delta\) must be nonempty
on \(\mathcal L\), giving \(tq^{t-1}M(q)\). For the particular subset
\(\{s,u\}\) the columns just eliminated correspond exactly to the
union of \(\Gamma=\varnothing\) and \(\Delta=\varnothing\) on
\(\mathcal L\), leaving \(q^{t-2}M(q)\). Every other subset of size
at least two allows all configurations of \(\mathcal L\). Each short
particle at the top contributes degree one. This proves
\eqref{eq:three-many}, with the forest basis in the empty-subset
summand and the indicated coordinates elsewhere.

\paragraph{One short chain and \(k=h=3\).}
If \(\mathcal L\) is empty, the remainder of the monic linear factor
modulo \(X^3\) contains the coefficient \(1\), so both sides of
\eqref{eq:three-one} vanish. Otherwise
apply Proposition~\ref{prop:pool} with \(\mathcal S=T\), \(a=b=1\)
and \(e=2\). The remaining widths are \(2,2\), and the two rectangular
Schur classes of the short chain have degrees zero and one. This gives
\eqref{eq:three-one} and the required representatives. All the bases
above were obtained over \(\mathbb Z\) and persist after arbitrary
extension of scalars.
\end{proof}

\clearpage
\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.
\end{document}